\documentclass[journal,draftcls,onecolumn,twoside]{IEEEtran}
\usepackage[T1]{fontenc}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,booktabs,cite,graphicx,tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[unicode,hidelinks]{hyperref}
\allowdisplaybreaks[1]
\definecolor{fRed}{RGB}{190,35,45}
\definecolor{fBlue}{RGB}{0,82,153}
\tikzset{
 paperfig/.style={x=1cm,y=-1cm,line cap=round,line join=round,
   every node/.style={font=\normalfont\normalsize,text=black,
                      inner sep=1pt,outer sep=0pt}},
 fhead/.style={font=\normalfont\normalsize\bfseries},
 fguide/.style={draw=black,line width=.34pt},
 farr/.style={draw=black,line width=.83pt,-{Stealth[length=4.65pt,width=4.25pt]}}
}

\hypersetup{hidelinks,
pdftitle={Nonlinear Coding in Undirected Multiple-Unicast Networks},
pdfauthor={Sirui Liu, Zongpeng Li, Baochun Li},pdfdisplaydoctitle=true,bookmarksnumbered=true}
\newcommand{\F}{\mathbb F}
\newcommand{\fin}[1]{\mathbb F_{#1}}

\newcommand{\all}{\mathrm{all}}
\newcommand{\lin}{\mathrm{lin}}
\newcommand{\ab}{\mathrm{AG}}
\newcommand{\aff}{\mathrm{aff}}
\newcommand{\mix}{\mathrm{mix}}
\newcommand{\Z}{\mathbb Z}

\DeclareMathOperator{\rank}{rank}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}

\title{\fontsize{19pt}{25pt}\selectfont Nonlinear Coding in Undirected Multiple-Unicast Networks}
\author{Sirui~Liu,~\IEEEmembership{Student~Member,~IEEE,}
Zongpeng~Li,~\IEEEmembership{Senior~Member,~IEEE,}
and~Baochun~Li,~\IEEEmembership{Fellow,~IEEE}%
\thanks{The corresponding author is Zongpeng Li.}%
\thanks{Sirui Liu is with the Institute for Network Sciences \& Cyberspace, Tsinghua University, Beijing, China, and also with Quan Cheng Laboratory, Shandong, China (email:~\href{mailto:liu-sr24@mails.tsinghua.edu.cn}{\mbox{liu-sr24@mails.tsinghua.edu.cn}}).}%
\thanks{Zongpeng Li is with Quan Cheng Laboratory, Shandong, China, and also with the Institute for Network Sciences \& Cyberspace, Tsinghua University, Beijing, China (email:~\href{mailto:zongpeng@tsinghua.edu.cn}{\mbox{zongpeng@tsinghua.edu.cn}}).}%
\thanks{Baochun Li is with the Department of Electrical and Computer Engineering at the University of Toronto, Toronto, ON, Canada (email:~\href{mailto:bli@ece.toronto.edu}{\mbox{bli@ece.toronto.edu}}).}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
In undirected multiple-unicast networks, both directions share each edge's capacity. Fractional routing forwards independent messages along source--destination paths, whereas network coding allows intermediate nodes to encode them before transmission. The multiple unicast conjecture, which asserted that coding could not outperform routing, was recently refuted using linear codes. For $k$ sessions, the maximum common-rate gain over routing is $\Theta(\log k)$ for both linear and general network coding. Whether more general codes could outperform linear codes, and by how much, remained open. For every sufficiently large $k$, we construct an undirected $k$-session network where Abelian group coding outperforms vector linear coding and general network coding outperforms Abelian group coding. Both optimal common-rate ratios are $\Omega((\log k)^\alpha)$. The optimal sum-rate ratios are $\Omega((\log\log k)^\alpha)$ and $\Omega((\log k)^\alpha)$, respectively, for an absolute constant $\alpha>0$. We bound the undirected multicommodity flow-cut gap by $\log_2\tau+O(1)$, where $\tau$ is the demand graph's vertex cover number. Hence $\log_2 k+O(1)$ bounds all four ratios on every undirected $k$-session network. We prove that splitting each edge's capacity among prime fields for independent vector linear coding yields exactly the Abelian group rate region. We bound linear and Abelian group coding rates using matrix rank distances over finite fields and develop a unified amplification method. If a scheme's common rate exceeds the fractional routing optimum or a matrix rank-distance bound for vector linear coding over a given finite field, however slightly, we simultaneously amplify its common-rate and sum-rate gains over the corresponding class without bound.
\end{abstract}
\begin{IEEEkeywords}
Network coding, multiple unicast, Abelian groups, vector linear coding, nonlinear coding.
\end{IEEEkeywords}

\section{Introduction}\label{sec:intro}
In an undirected multiple-unicast network, the two directions of each edge share its capacity, and each session carries an independent message from a source to a designated destination. Fractional routing allows messages to be split and forwarded along paths, whereas network coding allows intermediate nodes to combine the messages they receive before forwarding them. In directed networks, network coding can outperform fractional routing. For undirected multiple-unicast networks, Li and Li~\cite{lili} and, independently, Harvey, Kleinberg, and Lehman~\cite{hkl} proposed the multiple unicast conjecture in 2004. It asserted that no network coding scheme could achieve a higher rate than fractional routing. The conjecture attracted considerable attention over the next two decades~\cite{jvy06,hkl06,ay08,lm09,lw12,xiahou14,yin18,qt22,space25,vt25,dominance26,vt26,interaction26,beyond26,cc26,singlesink26,transcript26,minor26}. Recent work refuted the multiple unicast conjecture using linear network codes~\cite{zll,bh} and further showed that, among undirected networks with $k$ sessions, the maximum common-rate gain over fractional routing is $\Theta(\log k)$ for both linear and general network coding~\cite{bourgain,llr,ar,cao}.

All these comparisons, however, use fractional routing as the baseline. It remained unclear whether more general coding classes could outperform linear coding on the same undirected network and, if so, by how much. In directed networks, linear network coding is always optimal for single-source multicast~\cite{lyc}. For general directed networks, however, Dougherty, Freiling, and Zeger~\cite{dfz} proved that vector linear network coding does not always attain the optimal rate. Blasiak, Kleinberg, and Lubetzky~\cite{bkl} subsequently showed that nonlinear network coding can achieve an unbounded rate advantage over vector linear coding. Abelian group network coding generalizes the algebraic structure of vector linear coding to finite Abelian groups and forms a natural intermediate class between vector linear coding and general network coding~\cite{wle}. The separation constructions for directed networks rely on edge directions and do not readily extend to undirected networks in which both directions share the capacity of each edge. The relative power of vector linear coding, Abelian group coding, and general network coding in undirected multiple-unicast networks thus remained unresolved.

We establish unbounded separations among these three coding classes on the same undirected multiple-unicast network and give an exact characterization of the power of Abelian group coding. Specifically, we prove that Abelian group coding outperforms vector linear coding and that general network coding outperforms Abelian group coding. In both comparisons, the common-rate and sum-rate gains are unbounded. We also show that the Abelian group rate region coincides with the rate region obtained by dividing the capacity of each edge among prime fields and running independent vector linear codes over those fields.

\subsection{Main Results}\label{sec:intro-results}
We give an informal overview of our five main results. Section~\ref{sec:main-theorems} gives the formal statements.

Consider an undirected multiple-unicast network $G$ with $k$ sessions. We compare three classes of coding schemes, namely vector linear coding, Abelian group coding, and general network coding, which imposes no algebraic constraints on the encoding maps. Denote their optimal common rates on $G$ by $R_{\lin}(G)$, $R_{\ab}(G)$, and $R_{\all}(G)$, respectively, and their optimal sum rates by $R_{\lin}^{\Sigma}(G)$, $R_{\ab}^{\Sigma}(G)$, and $R_{\all}^{\Sigma}(G)$, respectively. Section~\ref{sec:model} gives the formal definitions. These rates can be defined under either the zero-error or the vanishing-error criterion. Unless otherwise stated, the results in this subsection hold under both criteria.

\smallskip
\noindent\textbf{\hyperref[thm:main]{1) Unbounded separations on the same network.}}\enspace
For every undirected multiple-unicast network $G$, the inclusions among the coding classes give
\begin{equation}\label{eq:intro-order}
 R_{\lin}(G)\le R_{\ab}(G)\le R_{\all}(G)
 \quad\text{and}\quad
 R_{\lin}^{\Sigma}(G)\le R_{\ab}^{\Sigma}(G)\le R_{\all}^{\Sigma}(G).
\end{equation}
For every sufficiently large $k$, we construct a simple connected bipartite graph $G$ of maximum degree three with unit edge capacities and $k$ sessions on which the four ratios of successive terms in these chains simultaneously satisfy
\begin{equation}\label{eq:intro-separations}
 \frac{R_{\ab}(G)}{R_{\lin}(G)}\ge c(\log k)^\alpha,\quad
 \frac{R_{\all}(G)}{R_{\ab}(G)}\ge c(\log k)^\alpha,\qquad
 \frac{R_{\ab}^\Sigma(G)}{R_{\lin}^\Sigma(G)}\ge c(\log\log k)^\alpha,\quad
 \frac{R_{\all}^\Sigma(G)}{R_{\ab}^\Sigma(G)}\ge c(\log k)^\alpha,
\end{equation}
where $c,\alpha>0$ are absolute constants. On every undirected multiple-unicast network with $k$ sessions in which each source is connected to its destination, all four ratios are at most $\log_2 k+O(1)$.

\smallskip
\noindent\textbf{\hyperref[thm:layers]{2) The rate region of Abelian group coding.}}\enspace
A vector linear coding scheme must use a single finite field. Suppose we divide the capacity of each edge among finitely many prime fields, run vector linear codes independently over these fields, and add the resulting rates for each session. We show that this form of parallel coding has exactly the same achievable rate region as Abelian group coding.

Parallel coding allows different parts of the network to use their preferred characteristics, but each packet stays within one prime field. General network coding allows intermediate nodes to change the representation of a packet so that linear codes over fields of different characteristics can act on it in succession. Our construction exploits this limitation of Abelian group coding to obtain an unbounded separation from general network coding.

To establish these separations, we also develop a family of rate bounds and a method for amplifying rate gaps.

\smallskip
\noindent\textbf{\hyperref[thm:ag-rank]{3) A matrix rank-distance bound for Abelian group coding.}}\enspace
By linear programming duality for multicommodity flow, the shortest-path distance inequalities induced by all nonnegative edge lengths characterize the achievable rate region of fractional routing. Since linear network coding can outperform fractional routing, these inequalities do not always hold for network coding. On the other hand, bounds such as the cut-set bound apply to all network codes regardless of their algebraic structure. They can distinguish neither vector linear coding from general network coding nor one field characteristic from another. Li, Li, and Liu~\cite{lll} used matrix rank distances to bound the communication cost of fractional routing. We label the vertices with square matrices of a common order over a finite field $\mathbb F_q$ and define the distance between two vertices as the rank of the difference of their matrices. We prove that this distance gives a rate bound for vector linear coding over $\mathbb F_q$ that can depend on the field characteristic. Using the rate-region characterization above, we combine the matrix rank-distance inequalities over the prime fields. Taking the infimum of the distances for each source--destination pair and the supremum of the lengths for each edge gives a uniform rate bound for Abelian group coding.

\smallskip
\noindent\textbf{\hyperref[thm:amplify]{4) A unified method for amplifying rate gaps.}}\enspace
Establishing a small constant rate gain on a finite network is easier than directly constructing a family of undirected networks with unbounded gains. We develop a unified method for amplifying such gaps. Suppose a scheme on a finite undirected network achieves a common rate above the optimum for fractional routing or a matrix rank-distance bound for vector linear coding over a given finite field $\mathbb F_q$. Even if the margin is arbitrarily small, we construct a single sequence of undirected networks on which both the optimal common-rate ratio and the optimal sum-rate ratio tend to infinity. The comparison is with fractional routing in the first case and vector linear coding over $\mathbb F_q$ in the second. If the original scheme is linear over a finite field, the amplified scheme remains linear over that field. For fractional routing, the common-rate result also gives a new proof of the gap amplification theorem of Braverman, Garg, and Schvartzman~\cite{bgs}.

\smallskip
\noindent\textbf{\hyperref[thm:flow-cut]{5) The flow-cut gap for undirected multicommodity flow.}}\enspace
The flow-cut gap is the ratio of the minimum cut ratio to the maximum concurrent flow value. The demand graph has an edge for each source--destination pair with positive demand. Let $\tau$ be its vertex cover number. We sharpen the $O(\log\tau)$ bound of G{\"u}nl{\"u}k~\cite{gunluk} on the flow-cut gap to $\log_2\tau+C$ for an absolute constant $C$.

Together with the cut-set bound, this implies that dividing any rate vector achievable by general network coding by $\log_2\tau+C$ yields a rate vector achievable by fractional routing. The sources form a vertex cover of the demand graph, so $\tau\leq k$, giving the universal upper bound on all four rate ratios. The same proof shows that every $n$-point metric space embeds into $L_1$ with distortion at most $\log_2 n+O(1)$.

\subsection{Overview of the Method}\label{sec:intro-method}
Our separations exploit algebraic differences between fields of different characteristics. A vector linear coding scheme uses a single finite field. In the equivalent parallel representation of Abelian group coding, different parts of the network can use different characteristics, but the codes over distinct prime fields operate independently. General network coding allows intermediate nodes to change the representation of a packet so that linear codes over fields of different characteristics can act on the same packet in succession.

With this distinction in mind, fix an arbitrarily small $\varepsilon>0$ and consider two undirected subnetworks with conflicting requirements on the field characteristic. The first supports common rate $1$ over $\fin2$, while every vector linear code over a field of odd characteristic has average rate at most $\varepsilon$. The second supports common rate $1$ over $\fin3$, while every vector linear code over a field of characteristic two has average rate at most $\varepsilon$. For the parallel connection, we retain the sessions of the two connected subnetworks and join the subnetworks by a single edge. Abelian group coding can then achieve common rate $1$ on both subnetworks simultaneously by using $\fin2$ on the first and $\fin3$ on the second. A vector linear coding scheme must use a single finite field and therefore faces the rate bound on one of the two subnetworks. To connect the subnetworks in series, we take copies of each and pair the destinations of the first with the sources of the second as in Section~\ref{sec:join}. We join each matched pair by an edge and combine the corresponding sessions into a single end-to-end session. General network coding can then approach common rate $1$ by using a linear code over $\fin2$ on the first subnetwork, converting each packet once at the junction, and using a linear code over $\fin3$ on the second. Each prime-field component of an Abelian group code is subject to the rate bound on one of the two subnetworks.

The proof of the separations proceeds in four steps. First, we characterize the Abelian group rate region, reducing the task of bounding Abelian group coding rates to that of bounding vector linear coding rates over prime fields. Second, we construct the two undirected subnetworks whose coding rates depend on the field characteristic. Third, we show that joint coding across the subnetworks cannot circumvent their rate bounds after we connect them in parallel or in series. Fourth, we extend the separation for parallel subnetworks to the sum rate and attain the four lower bounds on the rate ratios simultaneously on a single connected graph. We outline the main ideas below and conclude with the argument for the universal upper bound of $\log_2 k+O(1)$.

\noindent\textbf{Reducing Abelian group coding to vector linear coding over prime fields.}\enspace By the structure theorem for finite Abelian groups, homomorphisms act separately on the primary components associated with distinct primes. The difficulty lies in higher powers of a single prime. For example, $\mathbb Z/p^2\mathbb Z$ cannot be viewed as a vector space over $\mathbb F_p$. We use a family of subgroups indexed by primes and powers. Each layer is a vector space over the corresponding prime field, the product of the sizes of the layers equals the size of the original group, and every homomorphism maps each layer into the corresponding layer of the target group. Restricting all source messages simultaneously to their respective subgroups in a given layer yields a vector linear code over a prime field. Running these codes in parallel on independent messages preserves the original rate vector without increasing the capacity used on any edge. Conversely, parallel vector linear codes over prime fields form an Abelian group code, which completes the characterization.

\noindent\textbf{Rate bounds from matrix rank distances.}\enspace In light of this characterization, the key to separating the three coding classes is to construct undirected subnetworks whose coding rates depend on the field characteristic. We first need a rate bound that distinguishes between characteristics. For fractional routing, assign nonnegative lengths to the edges. Every path has length at least the shortest-path distance between its endpoints. Thus the sum of the session rates weighted by the source--destination distances is at most the sum of the edge capacities weighted by the edge lengths. This path argument breaks down for vector linear coding because intermediate nodes can combine several messages linearly. Li, Li, and Liu~\cite{lll} used matrix rank distances to bound the communication cost of fractional routing. We show that these distances also bound vector linear coding rates when the matrices are over the same finite field as the code. Specifically, we assign square matrices of a common order to the vertices and define the distance between two vertices as the rank of the difference of their matrices. We construct a vector space from these matrices and the linear combinations known to the vertices. Sending one field symbol along an edge increases the dimension of this space by at most the length of the edge. By the end of communication, each destination can recover its source message. The total increase in dimension is therefore at least the weighted sum of the source symbol counts, with each session weighted by its source--destination distance. Comparing the two bounds on the total increase gives a distance inequality of the same form as for fractional routing. In particular, if all source--destination distances are equal and positive, the average rate is at most the capacity-weighted total edge length divided by the sum of the source--destination distances.

\noindent\textbf{Constructing a finite base network.}\enspace We first construct a finite undirected network on which vector linear coding over $\fin2$ achieves common rate $1$, while the matrix rank-distance bound is below $1$ over every field of odd characteristic. We use two low-rank matrices. One lets us compute the required linear combinations with fewer transmissions. The other gives vertex labels for which the capacity-weighted total edge length is less than the sum of the source--destination distances. Over a single finite field, two matrices satisfying the conditions of the construction cannot both have sufficiently low rank. Over fields of different characteristics, a construction based on set intersections achieves both rank bounds.

A further difficulty is that each destination must recover its entire source message. Introducing auxiliary sessions to carry intermediate sums could offset the savings from low rank. Drawing on reversible computation~\cite{zll,bennett}, we let the paths carrying the original messages also carry prefix sums. Other sessions can read the intermediate sums along the way, and the receiving node can recover all the original messages by subtraction. This avoids auxiliary sessions. Exchanging the roles of the two matrices gives a base network on which the common rate $1$ is achievable over $\fin3$ and the matrix rank-distance bound is below $1$ in characteristic two. The same method applies to any pair of distinct primes.

\noindent\textbf{Amplifying a constant gap on an integer grid.}\enspace To reduce the rate bound on the base network from a constant below $1$ to an arbitrarily small $\varepsilon$, we follow the recursive amplification idea of Braverman, Garg, and Schvartzman~\cite{bgs}. We treat each transmission on an edge of the base network as a new unicast demand and use copies of the base network itself to meet these demands.

The construction in~\cite{bgs} uses high-girth bipartite graphs to control shortest-path distances in the composed network. This approach does not directly ensure that matrix rank distances multiply under recursive composition. We exploit the fact that the rank of a tensor product of matrices equals the product of their ranks. We arrange the layers on a high-dimensional integer grid and use translations to match the demands of one layer to the transmissions of the next. We label the grid so that the matrix difference across each edge and each source--destination pair is the tensor product of the corresponding matrix differences in the individual layers. Recursive execution of the original linear code still achieves common rate $1$ over its field, while the upper bound on the average rate over the comparison fields decays exponentially with the number of layers.

The full grid is independent of the choice of distance. The construction works for any distance that bounds the rates of the class under consideration and multiplies under grid composition. When the source--destination distances in the base protocol differ, a code may concentrate on sessions with short distances. To bound both the common rate and the sum rate, we group the grid sessions by distance and retain only the group with the largest total distance. Since permuting the factors leaves their product unchanged, the number of groups grows at most polynomially with the number of layers. The resulting average-rate bound still decays exponentially. Applying the grid construction to shortest-path distances gives a new proof of the gap amplification theorem in~\cite{bgs}.

\noindent\textbf{Rate bounds for joint coding across subnetworks.}\enspace Once the subnetworks are connected, a code can operate jointly across them and can even send information backwards along the connecting edges. We therefore need to show that the rate bounds for the individual subnetworks still hold.

In a parallel connection, each subnetwork meets the rest of the graph at a single vertex. After setting all outside source messages to zero, this vertex can simulate all outside operations locally. The original rate bound for the subnetwork thus continues to hold.

In a series connection, we pair sessions across copies of the two subnetworks so that all first-stage destinations feeding the same second-stage copy have the same matrix label. In every field of odd characteristic, we can then extend the first-stage labeling by assigning a constant label to each second-stage copy. All edges within the second stage and all connecting edges have length zero, and the end-to-end source--destination distances are preserved. In characteristic two, we reverse the roles of the stages.

Bounding the average rate over each prime field separately does not suffice for Abelian group coding, since a code can use arbitrarily many prime fields at once. The key is that after normalization, corresponding edges have identical lengths over all fields of odd characteristic, and every source--destination distance is $1$. When we sum the distance inequalities over the odd prime fields, the capacity shares on each edge therefore add up with the same coefficient, so we count the capacity of each edge only once. The sum of the average rates over all odd prime fields is thus at most $\varepsilon$. Including the characteristic-two component gives an average rate of at most $2\varepsilon$ for Abelian group coding. General network coding can approach common rate $1$ with just one change of packet representation between the two stages.

\begingroup
\clubpenalty=10000
\noindent\textbf{Making all four rate ratios unbounded simultaneously.}\enspace Connecting two subnetworks in parallel suffices to separate the common rates of vector linear and Abelian group coding, but the ratio of their sum rates remains bounded. In these two subnetworks, each session has a dedicated unit-capacity edge at its destination leaf, so its rate is at most one. By serving the larger group of sessions at unit rate, a vector linear code achieves at least half the optimal sum rate of Abelian group coding. We therefore organize the subnetworks into groups and let the number of groups grow with the number of sessions. Each group supports unit rate in its chosen characteristic, while vector linear coding over any one finite field can achieve a high average rate in at most one group. Dividing the sessions as evenly as possible among the groups and connecting the groups in parallel extends the separation to the sum rate.
\par\endgroup

Finally, we combine three parts into one connected graph. The first connects two subnetworks for different characteristics in parallel. It accounts for only a small fraction of the sessions and limits the common rate of vector linear coding. The second connects many groups in parallel to separate the sum rates of Abelian group and vector linear coding. The third assigns most of the sessions to copies of a smaller series network to separate general network coding from Abelian group coding. We choose the size of each copy so that fractional routing alone guarantees a sufficiently high common rate for Abelian group coding. At the same time, the first and third parts together contribute negligibly to the Abelian group sum rate compared with a single group in the second part. Choosing the number of sessions in each part and the amplification depths appropriately gives all four lower bounds on the same network.

\noindent\textbf{Bounding the flow-cut gap by random cuts.}\enspace We sample vertices independently from a minimum vertex cover of the demand graph, decreasing the sampling probability from one level to the next. The union of balls of equal radius centered at the sampled vertices forms one side of a cut. We choose the sampling probabilities so that the lower bounds on the separation probabilities telescope across levels. The total weight separating each demand pair is then at least its distance, while the total weight cutting each edge is at most $\log_2\tau+O(1)$ times its length.

\subsection{Organization}\label{sec:intro-organization}
Section~\ref{sec:related} reviews related work. Section~\ref{sec:model} presents the model and main results. Section~\ref{sec:price} proves the layerwise linearization theorem and the matrix rank-distance bounds. Sections~\ref{sec:pair} and~\ref{sec:grid} construct and amplify a gap between different characteristics. Sections~\ref{sec:join} and~\ref{sec:parallel} prove the four lower bounds using series and parallel connections. Section~\ref{sec:upper} bounds the flow-cut gap and derives upper bounds on network coding rates and on the distortion of metric embeddings. Section~\ref{sec:discussion} concludes the paper.

\section{Related Work}\label{sec:related}

\subsection{Separating nonlinear and linear coding in directed networks}\label{sec:related-directed}

In directed networks, the power of linear coding depends on the characteristic of the field. Dougherty, Freiling, and Zeger~\cite{dfz} exploited this dependence by combining two networks with conflicting requirements on the field characteristic. The resulting network has optimal rate $1$ under general network coding and only $10/11$ under vector linear coding. To achieve rate $1$, one subnetwork requires a field of characteristic two and the other a field of odd characteristic, so no single field suffices for both. Das and Rai~\cite{dasrai} further showed that for any positive rational rate and any finite or cofinite set of primes, there is a directed multiple-unicast network on which vector linear coding achieves that rate over a finite field if and only if its characteristic belongs to the prescribed set.

Starting from such a conflict between characteristics, Blasiak, Kleinberg, and Lubetzky~\cite{bkl} amplified a constant advantage of nonlinear over linear coding into an unbounded one. They used the different representability properties of the Fano and non-Fano matroids to construct two index coding instances with optimal linear codes over $\fin2$ and $\fin3$, respectively. By taking repeated lexicographic products, they obtained a polynomial gap in the number of messages between nonlinear and vector linear coding. Lovett~\cite{lovett} established an unbounded gap directly in directed multiple-unicast networks. Starting with a network of $10$ sessions, he recursively composed networks using hypergraphs of high girth.

These constructions rely on edge directions. Once edges become undirected, receivers can obtain additional information by traversing paths in reverse, and the restrictions on the field characteristic may disappear. To obtain a similar separation in undirected multiple-unicast networks, we first need an upper bound on linear coding rates that distinguishes field characteristics and remains valid when edges carry information in both directions.

\subsection{Coding advantages in undirected multiple-unicast networks}\label{sec:related-undirected}

Li and Li~\cite{lili} and, independently, Harvey, Kleinberg, and Lehman~\cite{hkl} proposed the multiple unicast conjecture in 2004. The conjecture attracted considerable attention over the next two decades~\cite{jvy06,hkl06,ay08,lm09,lw12,xiahou14,yin18,qt22,space25,vt25,dominance26,vt26,interaction26,beyond26,cc26,singlesink26,transcript26,minor26}. Li and Li~\cite[Section~3.2]{lili} also proved that the throughput and communication cost formulations of the conjecture are equivalent. For given demands, the minimum cost of fractional routing is the sum of the costs of sending each message along a shortest path. A network code meeting the same demands at a lower cost therefore refutes the conjecture.

Recently, Zhang~\emph{et al.}~\cite{zll} and Braverman and He~\cite{bh} each refuted the multiple unicast conjecture using linear network codes. For example, the network of Braverman and He~\cite{bh} has $157$ unicast sessions, each with source--destination distance at least $5$. Delivering one symbol per session thus requires at least $785$ symbol transmissions by fractional routing, whereas a linear code over $\fin9$ uses only $735$.

Long before the conjecture was refuted, Braverman, Garg, and Schvartzman~\cite{bgs} proved that any advantage of network coding over fractional routing, however small, can be amplified into an unbounded one. Together with the recent counterexamples, their result gives an unbounded coding advantage over fractional routing. Cao~\cite{cao} subsequently established that the maximum common-rate gain is $\Theta(\log k)$, matching the order of the upper bound from the classical multicommodity flow-cut gap~\cite{bourgain,llr,ar}. In his construction, linear codes over the fixed field $\fin{4096}$ attain the optimal common rate of $1$ under general network coding.

The coding advantage in some of these constructions is independent of the field characteristic. Zhang~\emph{et al.}~\cite[Theorem~VII.2]{zll} constructed a family of undirected networks on which the optimal common rate of fractional routing tends to zero. Their encoding and decoding identities hold over the integers, so the same scheme approaches common rate $1$ over every nontrivial finite Abelian group. In the base networks we need, linear coding achieves common rate $1$ over one finite field, while the rates of linear codes over fields of certain other characteristics are bounded away from $1$.

In their work on undirected multiple unicast and external-memory integer sorting, Li, Li, and Liu~\cite{lll} assigned a rational matrix to each vertex and defined the distance between two vertices as the rank of the difference of their matrices. This gave a lower bound on the communication cost of fractional routing. We prove that when the matrices are over the same finite field as the code, the matrix rank distance also gives a lower bound on the communication cost of vector linear coding over that field. This allows us to compare linear coding rates over different finite fields using communication costs. Cao~\cite[Lemma~10.1]{cao-cut} independently obtained the common-rate version of this bound.

\subsection{Abelian group network coding}

Finite-dimensional vector spaces over finite fields form finite Abelian groups under addition, and linear maps preserve addition. Extending this algebraic structure to arbitrary finite Abelian groups gives Abelian group network coding. Chan~\cite{chan-abelian} studied the achievable rate region of these codes using cosets of subgroups of a finite Abelian group. Chan and Grant~\cite{chan-grant} used the fact that entropy functions representable by Abelian groups satisfy the Ingleton inequality to show that Abelian group codes need not attain the optimal rate under general network coding in directed networks.

The algebraic structure of Abelian group codes has also proved useful in the edge removal problem. Wei and Langberg~\cite{wei-langberg} showed that in a directed network using Abelian group codes, removing an edge of capacity $\lambda$ reduces the achievable rate of each source by at most $\lambda$. Wei~\emph{et al.}~\cite{wle-local} studied how the rate loss depends on the algebraic structure of the encoding function on the removed edge. They also proved that a group network code with error probability less than $1/2$ admits zero-error decoding at the same rates and block length. For general network coding in undirected networks, Langberg and Effros~\cite{le-undirected} bounded the rate loss per source by $O(\lambda)$, where the implicit constant may depend on the network. They used this bound to prove that the zero-error and vanishing-error capacity regions coincide.

To understand group network codes in terms of local operations at the nodes, Wei~\emph{et al.}~\cite{wle} studied the relation between coset representations and coordinate-wise linearity. We use their joint coset representation to characterize the relation between Abelian group coding and vector linear coding. Chan~\cite{chan-abelian} observed that time sharing among linear codes over different finite fields yields an Abelian group code. Theorem~\ref{thm:layers} shows that allocating the capacity of each edge separately among prime fields and running independent vector linear codes over those fields yields exactly the Abelian group rate region.

\subsection{Undirected multicommodity flow and metric embeddings}\label{sec:related-metrics}

Every rate vector achievable by network coding satisfies the cut-set bound. An upper bound on the flow-cut gap for undirected multicommodity flow therefore also bounds the rate advantage of network coding over fractional routing. Using Bourgain's metric embedding method~\cite{bourgain}, Linial, London, and Rabinovich~\cite{llr} and Aumann and Rabani~\cite{ar} proved that the flow-cut gap in an undirected network with $k$ commodities is at most $O(\log k)$.

When several commodities share endpoints, the vertex cover number $\tau$ of the demand graph can be much smaller than $k$. G{\"u}nl{\"u}k~\cite{gunluk} improved the upper bound to $O(\log\tau)$. Chekuri, Shepherd, and Weibel~\cite{csw} later gave a short proof by reducing the problem to an instance with at most $\tau^2$ commodities and applying the earlier $O(\log k)$ bound.

The leading constant in the flow-cut gap bound is closely related to the distortion of metric embeddings. If every $n$-point metric space embeds into $L_1$ with distortion at most $D(n)$, then every undirected network with $n$ vertices has flow-cut gap at most $D(n)$~\cite{deza-laurent,gnrs}. Garg's cut packing~\cite[Theorem~3.1]{garg-cuts} yields an $L_1$ embedding of every $n$-point metric space with distortion at most
\begin{equation}\label{eq:harmonic-bound}
 2H_n=2\sum_{i=1}^n\frac1i=(2\ln 2)\log_2 n+O(1).
\end{equation}
We sample vertices from a minimum vertex cover of the demand graph to construct random cuts in the original graph and obtain a flow-cut gap of at most $\log_2\tau+O(1)$. Sampling from the entire metric space yields an $L_1$ embedding with distortion at most $\log_2 n+O(1)$. Thus, when both bounds are expressed in terms of $n$, we reduce the coefficient of $\log_2 n$ from $2\ln 2\approx1.3863$ to $1$.

\section{Network Model and Main Results}\label{sec:model}
\subsection{Undirected multiple-unicast networks}
Let $G=(V,E)$ be a finite connected undirected graph. Both directions of each edge $e\in E$ share its capacity $c_e>0$. The network has $k\geq 1$ unicast sessions. Session $i$ has source $s_i$ and destination $t_i$, with $s_i\ne t_i$. Different sessions may share vertices. Source $s_i$ holds a message $W_i$ that destination $t_i$ must recover. The messages are independent, and $W_i$ is uniform on a nonempty finite alphabet $S_i$. Intermediate constructions may have parallel edges and multiple connected components. Each edge has its own capacity.

A coding scheme of duration $T>0$ consists of a finite sequence of transmissions. Their order, edges, directions, and alphabets are fixed in advance, independently of the message values. A vertex's local information consists of all source messages it holds and all symbols it has received so far. In transmission $j$, the sender transmits a symbol from a nonempty finite alphabet $U_j$ to the receiver along edge $e(j)$. The symbol is a deterministic function of the sender's local information. Since the two directions share the capacity of each edge, the scheme must satisfy
\begin{equation}\label{eq:edge-budget}
 \sum_{j:\,e(j)=e}\log_2|U_j|\le Tc_e,\qquad e\in E.
\end{equation}
After all transmissions, destination $t_i$ uses its local information to produce an estimate $\widehat W_i$ of $W_i$. The joint error probability of the scheme is
\begin{equation}\label{eq:joint-error}
 P_e=\Pr\left[\bigcup_{i=1}^{k}\{\widehat W_i\ne W_i\}\right].
\end{equation}
A rate vector $\mathbf r=(r_1,\ldots,r_k)\in\mathbb R_{\geq 0}^k$ is achievable with vanishing error if there is a sequence of coding schemes with durations $T_n\to\infty$ and joint error probabilities tending to zero such that the source alphabets $S_i^{(n)}$ of the $n$th scheme satisfy
\begin{equation}\label{eq:achievable-rate}
 \liminf_{n\to\infty}\frac{\log_2|S_i^{(n)}|}{T_n}\geq r_i,\qquad i=1,\ldots,k.
\end{equation}
If we further require every scheme in the sequence to have zero joint error probability, we say that $\mathbf r$ is achievable with zero error.

\subsection{Coding schemes and achievable rate regions}
\noindent\textbf{Fractional routing ($\mathrm{route}$).}\enspace Let $\mathcal P_i$ be the set of all simple paths from $s_i$ to $t_i$. Fractional routing achieves $\mathbf r$ if there are nonnegative path flows $x_{iP}$ satisfying
\begin{equation}\label{eq:path-flows}
\begin{aligned}
 \sum_{P\in\mathcal P_i}x_{iP}&=r_i, & i&=1,\ldots,k,\\
 \sum_{i=1}^k\sum_{\substack{P\in\mathcal P_i\\e\in P}}x_{iP}&\leq c_e, & e&\in E.
\end{aligned}
\end{equation}

\noindent\textbf{General network coding ($\all$) and vector linear coding ($\lin$).}\enspace General network coding allows arbitrary deterministic encoding maps at each vertex. In a vector linear coding scheme, all source alphabets $S_i$ and transmission alphabets $U_j$ are finite-dimensional vector spaces over the same finite field, and all encoding maps are linear over that field. The dimensions may differ, and different coding schemes may use different fields. All coding classes in this paper allow arbitrary deterministic decoding maps.

\noindent\textbf{Abelian group network coding ($\ab$).}\enspace We represent each transmission by a directed edge in the time expansion of the network and use the joint coset representation of Wei~\emph{et al.}~\cite[Definitions~2 and~4]{wle}. Let $(X_f)_f$ list all source messages and transmitted symbols in a coding scheme. The scheme is an Abelian group network code if there exist a finite Abelian group $L$, a uniform random element $Z$ of $L$, and subgroups $L_f\leq L$ such that, after bijectively relabeling the support of each $X_f$,
\begin{equation}\label{eq:joint-cosets}
 (X_f)_f\overset{\mathrm d}{=}(Z+L_f)_f,
\end{equation}
where $\overset{\mathrm d}{=}$ denotes equality in joint distribution. Different coding schemes may use different finite Abelian groups. Write $U'_j\subseteq U_j$ for the support of the symbol sent in transmission $j$. The transmission still counts as $\log_2|U_j|$ bits toward the capacity constraint.

\noindent\textbf{Local affine coding ($\aff$) and parallel coding across characteristics ($\mix$).}\enspace To characterize the achievable rate region of Abelian group network coding, we consider two further classes of codes.

In local affine coding, the source alphabets $S_i$ and transmission alphabets $U_j$ may be different finite Abelian groups. Each encoding map is a homomorphism from the direct product of its input groups to its output group, followed by addition of a fixed element of the output group.

In parallel coding across characteristics, each source message is split into independent packets for vector linear coding schemes that run independently over finitely many prime fields. Each transmitted symbol is the tuple of the symbols sent by the individual schemes. A scheme idle during that transmission uses a zero-dimensional vector space as its transmission alphabet. On each edge, the total number of bits sent by all schemes must satisfy the capacity constraint.

Since a finite-dimensional vector space over a finite field forms a finite Abelian group under addition, both vector linear coding and parallel coding across characteristics are special cases of local affine coding.

\noindent\textbf{Achievable rate regions.}\enspace For each
\begin{equation}\label{eq:coding-classes}
 X\in\{\mathrm{route},\lin,\mix,\aff,\ab,\all\},
\end{equation}
let $\mathcal C_X(G)$ and $\mathcal C_X^0(G)$ denote the vanishing-error and zero-error achievable rate regions of $X$ on $G$, respectively.

We also write
\begin{equation}\label{eq:time-sharing}
 \mathcal C_{\mathrm{TS}}(G)=\overline{\operatorname{conv}}\,\mathcal C_{\lin}(G)
\end{equation}
for the achievable rate region of vector linear coding with network-wide time sharing. Time sharing among vector linear coding schemes over different finite fields uses the same time fractions throughout the network. Parallel coding across characteristics allows each edge to allocate its capacity among the prime fields independently.

\noindent\textbf{Common rate, sum rate, and average rate.}\enspace For a rate vector $\mathbf r$, define its common rate, sum rate, and average rate, respectively, by
\begin{equation}\label{eq:rate-measures}
 R_{\min}(\mathbf r)=\min_i r_i,\qquad R_{\Sigma}(\mathbf r)=\sum_i r_i,\qquad R_{\mathrm{avg}}(\mathbf r)=\frac1k\sum_i r_i.
\end{equation}
The optimal common rate and the optimal sum rate are
\begin{equation}\label{eq:optimal-rates}
 R_X(G)=\sup_{\mathbf r\in\mathcal C_X(G)}\min_i r_i,\qquad
 R_X^\Sigma(G)=\sup_{\mathbf r\in\mathcal C_X(G)}\sum_i r_i.
\end{equation}
Replacing $\mathcal C_X(G)$ by $\mathcal C_X^0(G)$ in these definitions gives the corresponding zero-error quantities.

Since the network is connected and all edge capacities are positive, forwarding along paths achieves a positive common rate with zero error. Thus the optimal common and sum rates are positive for each coding class. Applying the cut-set bound~\eqref{eq:cutset} to the singleton cut $\{s_i\}$ gives
\begin{equation}\label{eq:singleton-cut}
 r_i\leq\sum_{e\ni s_i}c_e,
\end{equation}
so these optimal rates are finite.

All logarithms without a specified base are natural.

\subsection{Main theorems}\label{sec:main-theorems}
We now state the five main results of Section~\ref{sec:intro-results} in full. Unless otherwise stated, the results on network coding hold under both zero error and vanishing error.

\begin{theorem}[Unbounded separations among three coding classes on the same network]\label{thm:main}
There exist absolute constants $c,C,\alpha>0$ such that for every sufficiently large positive integer $k$, there is a simple connected bipartite graph $G$ of maximum degree three with unit edge capacities and $k$ sessions whose $2k$ terminals are distinct leaves. The same network satisfies
\begin{equation}\label{eq:general-coding-optima}
 R_{\all}(G)=1,\qquad R_{\all}^\Sigma(G)=k,
\end{equation}
and all four inequalities
\begin{equation}\label{eq:chain-min}
 \frac{R_{\ab}(G)}{R_{\lin}(G)}\ge c(\log k)^\alpha,\qquad
 \frac{R_{\all}(G)}{R_{\ab}(G)}\ge c(\log k)^\alpha,
\end{equation}
\begin{equation}\label{eq:chain-sum}
 \frac{R_{\ab}^\Sigma(G)}{R_{\lin}^\Sigma(G)}\ge c(\log\log k)^\alpha,\qquad
 \frac{R_{\all}^\Sigma(G)}{R_{\ab}^\Sigma(G)}\ge c(\log k)^\alpha.
\end{equation}
The bounds in~\eqref{eq:chain-sum} still hold under network-wide time sharing among vector linear coding schemes over different finite fields.

For every undirected multiple-unicast network $G$ with $k$ sessions, we have
\begin{equation}\label{eq:universal-bounds}
 \frac{R_{\all}(G)}{R_{\lin}(G)}\leq\log_2 k+C,\qquad
 \frac{R_{\all}^\Sigma(G)}{R_{\lin}^\Sigma(G)}\leq\log_2 k+C.
\end{equation}
It follows that each of the four ratios between adjacent coding classes is also at most $\log_2 k+C$.
\end{theorem}

\begin{theorem}[The rate region of Abelian group coding]\label{thm:layers}
For every undirected multiple-unicast network $G$,
\begin{equation}\label{eq:regions}
 \mathcal C_{\ab}(G)=\mathcal C_{\aff}(G)
 =\mathcal C_{\mix}(G)=\mathcal C_{\mix}^0(G).
\end{equation}
More precisely, every Abelian group network coding scheme with joint error probability below $1/2$ can be converted into a zero-error scheme that runs vector linear codes over prime fields in parallel. The conversion preserves the duration, the order, edge and direction of each transmission, and the size of each source alphabet. No transmission alphabet increases in size.
\end{theorem}

\begin{theorem}[A matrix rank-distance bound for Abelian group coding]
Let~\label{thm:ag-rank}$G=(V,E)$ be an undirected multiple-unicast network. For each prime $p$, choose a positive integer $m_p$ and a nonnegative real number $\lambda_p$. Assign a matrix $A_v^{(p)}\in\mathbb F_p^{m_p\times m_p}$ to each vertex $v\in V$ and define
\begin{equation}\label{eq:rank-metrics}
 d_p(u,v)=\lambda_p\operatorname{rank}_{\mathbb F_p}
 \bigl(A_u^{(p)}-A_v^{(p)}\bigr).
\end{equation}
For an edge $e=\{u,v\}$, write $d_p(e)=d_p(u,v)$. Every $\mathbf r\in\mathcal C_{\ab}(G)$ satisfies
\begin{equation}\label{eq:ag-rank}
 \sum_{i=1}^k r_i\inf_p d_p(s_i,t_i)
 \le \sum_{e\in E}c_e\sup_p d_p(e),
\end{equation}
where the infimum and supremum range over all primes $p$.
\end{theorem}

\begin{theorem}[A unified method for amplifying rate gaps]\label{thm:amplify}
Let $R_{\lin,\mathbb F}(G)$ and $R_{\lin,\mathbb F}^\Sigma(G)$ denote the optimal common rate and sum rate, respectively, of vector linear coding over a finite field $\mathbb F$. Let $X$ be general network coding or vector linear coding over a fixed finite field $\mathbb K$.

In either of the following cases, a common-rate gain on a finite undirected multiple-unicast network $G$ yields unbounded gains in both common rate and sum rate on the same sequence of networks.

\noindent 1) If $R_X(G)>R_{\mathrm{route}}(G)$, then there exist constants $c,\gamma>0$ and a sequence of undirected multiple-unicast networks $G_n$ with $k_n\to\infty$ sessions such that
\begin{equation}\label{eq:amp-route}
 \frac{R_X(G_n)}{R_{\mathrm{route}}(G_n)}\ge c(\log k_n)^\gamma,\qquad
 \frac{R_X^\Sigma(G_n)}{R_{\mathrm{route}}^\Sigma(G_n)}\ge c(\log k_n)^\gamma.
\end{equation}

\noindent 2) Suppose that for some finite field $\mathbb F$ and square matrices $(A_v)_{v\in V}$ of the same order over $\mathbb F$, the matrix rank distance $d(u,v)=\operatorname{rank}_{\mathbb F}(A_u-A_v)$ satisfies
\begin{equation}\label{eq:rank-criterion}
 R_X(G)\sum_{i=1}^k d(s_i,t_i)>\sum_{e\in E}c_e d(e),
\end{equation}
where $d(e)=d(u,v)$ for $e=\{u,v\}$. Then there exist constants $c,\gamma>0$ and a sequence of undirected multiple-unicast networks $G_n$ with $k_n\to\infty$ sessions such that
\begin{equation}\label{eq:amp-field}
 \frac{R_X(G_n)}{R_{\lin,\mathbb F}(G_n)}\ge c(\log k_n)^\gamma,\qquad
 \frac{R_X^\Sigma(G_n)}{R_{\lin,\mathbb F}^\Sigma(G_n)}\ge c(\log k_n)^\gamma.
\end{equation}
\end{theorem}

Finally, consider undirected multicommodity flow on $G$ with $k$ source--destination pairs $(s_i,t_i)$ and demands $D_i\geq 0$, at least one of which is positive. The demand graph has vertex set $V$ and an edge $\{s_i,t_i\}$ for each positive demand. For any $U\subseteq V$, write the total demand and capacity across the cut as
\begin{equation}\label{eq:cut-demands}
 D(U)=\sum_{i:\,|U\cap\{s_i,t_i\}|=1}D_i,\qquad
 c(\partial U)=\sum_{e\in\partial U}c_e.
\end{equation}
The minimum cut ratio is $\Phi=\min_{U:\,D(U)>0}c(\partial U)/D(U)$. The maximum concurrent flow value $\lambda^*$ is the largest $\lambda$ for which fractional routing can achieve $(\lambda D_i)_{i=1}^k$. The capacity constraints imply $\lambda^*\leq\Phi$. The ratio $\Phi/\lambda^*$ is the flow-cut gap.

\begin{theorem}[Flow-cut gap for undirected multicommodity flow]\label{thm:flow-cut}
There is an absolute constant $C>0$ such that every undirected multicommodity flow instance satisfies
\begin{equation}\label{eq:flow-cut-gap}
 \frac{\Phi}{\lambda^*}\leq\log_2\tau+C,
\end{equation}
where $\tau$ is the vertex cover number of the demand graph.
\end{theorem}

Section~\ref{sec:price} proves Theorems~\ref{thm:layers} and~\ref{thm:ag-rank}, and Section~\ref{sec:grid} proves Theorem~\ref{thm:amplify}. Section~\ref{sec:pair} constructs finite base networks with a constant rate gain. Sections~\ref{sec:join} and~\ref{sec:parallel} use these results to prove the four lower bounds in Theorem~\ref{thm:main}. Section~\ref{sec:upper} proves Theorem~\ref{thm:flow-cut} and derives the universal upper bounds in Theorem~\ref{thm:main}.

\section{The Rate Region and Matrix Rank-Distance Bounds for Abelian Group Coding}\label{sec:price}
Homomorphisms preserve the primary components of a finite Abelian group, but a cyclic group of order $\ell^a$ with $a>1$ admits no vector space structure over $\fin\ell$. To apply matrix rank-distance bounds over finite fields, we extract vector linear codes from each primary component one layer at a time. The layers share the capacity of each edge, which lets us combine the bounds over the prime fields into one rate bound for the network.

\subsection{Layerwise linearization of Abelian group codes}\label{sec:linearization}

\begin{proof}[Proof of Theorem~\ref{thm:layers}]
\emph{Global homomorphisms and zero-error decoding.}\label{par:exact}
Use the joint coset representation to regard each $S_i$ and $U'_j$ as a quotient of $L$. Write $S=\prod_i S_i$. Independence and full support make the joint source projection $\pi:L\to S$ surjective. Transmission $j$ is determined by the sources, so its quotient map vanishes on $\ker\pi$ and induces a global homomorphism $f_j:S\to U'_j$~\cite[Theorem~4]{wle}.

Let $F:S\to O$ be the observation map of a vertex at a given time. Its components are the local source projections and the global homomorphisms for the symbols received so far. If this vertex sends $f_j$ next, causality gives $\ker F\subseteq\ker f_j$. If $F$ is the final observation at $t_i$, let $\pi_i:S\to S_i$ project onto the requested message. Given the observation, that message is uniform on a coset of $\pi_i(\ker F)$. A nontrivial subgroup would limit every decoder's success probability to $1/2$. Hence $\ker F\subseteq\ker\pi_i$, and the message can be recovered without error on the observation image~\cite[Theorem~4 of the preprint]{wle-local}. Thus for both transmission and decoding the required global map $f$ satisfies $\ker F\subseteq\ker f$.

\emph{Restricting all sources simultaneously.}
A cyclic summand of order $\ell^a$ should contribute $a$ symbols over $\fin\ell$. We need layers that every homomorphism preserves, independently of the cyclic decompositions chosen for the source and transmission groups. Multiplication by an integer commutes with all homomorphisms. Thus for each prime $\ell$ and integer $h\ge0$ we take the elements of $\ell^h M$ annihilated by $\ell$, setting
\begin{equation}\label{eq:group-layer}
 V_{\ell,h}(M)=\{x\in\ell^h M:\ell x=0\}.
\end{equation}
Fix a layer $V=V_{\ell,h}$. Each $V(M)$ is a vector space over $\fin\ell$, with $V(S)=\prod_i V(S_i)$, and every homomorphism $f:M\to N$ maps $V(M)$ into $V(N)$. Restrict all sources simultaneously to $V(S)$. By the kernel inclusion, the rule
\begin{equation}\label{eq:restricted-map}
                   F(x)\longmapsto f(x),\qquad x\in V(S),
\end{equation}
is well defined and $\fin\ell$-linear on the reachable subspace $F(V(S))\subseteq V(O)$. Setting it to zero on a complement gives a local linear map on all of $V(O)$. Induction along the schedule realizes exactly the restricted global maps and recovers the desired messages in this layer. The only extension needed is between vector spaces.

\emph{Running the layers in parallel.}
Each cyclic summand of order $\ell^a$ contributes one dimension at each of the levels $h=0,\ldots,a-1$ and nowhere else. Therefore
\begin{equation}\label{eq:layer-sizes}
                 \prod_{\ell,h}|V_{\ell,h}(M)|=|M|.
\end{equation}
Although the layers for a given prime are nested in the original group, each layer now gives a separate linear code. We run these codes on fresh independent messages and take the direct product of their alphabets. By~\eqref{eq:layer-sizes}, the resulting alphabet sizes are $|S_i|$ for source $i$ and $|U'_j|\le |U_j|$ for transmission $j$. All layers use the original transmission order, edges, and directions, so the parallel scheme meets every capacity constraint within the original duration.

Conversely, parallel codes are locally affine. For a locally affine code, subtract the zero-input value of each transmission. The resulting global maps are homomorphisms. Taking $S$ as the ambient group and the kernels of the source projections and global maps as the subgroups gives a joint coset representation. Hence
\begin{equation}\label{eq:region-inclusions}
 \mathcal C_{\mix}^0(G)\subseteq\mathcal C_{\mix}(G)
 \subseteq\mathcal C_{\aff}(G)\subseteq\mathcal C_{\ab}(G).
\end{equation}
For any $\mathbf r\in\mathcal C_{\ab}(G)$, the schemes in a sequence achieving $\mathbf r$ eventually have joint error probability below $1/2$. Applying the construction to this tail gives zero-error schemes with unchanged session rates. Thus $\mathbf r\in\mathcal C_{\mix}^0(G)$, proving~\eqref{eq:regions}.
\end{proof}

\subsection{Edge capacity allocation and network-wide time sharing}\label{sec:allocation}
The sum-rate separations in Theorem~\ref{thm:main} persist under network-wide time sharing among vector linear codes. To see why, we compare allocating capacity separately on each edge with using the same fractions throughout the network.
Fix the graph and the terminal pairs, and let $\mathbf c$ be the edge capacity vector. Write $\mathcal L_p(\mathbf u)$ for the zero-error rate region of vector linear codes over $\fin p$ with capacities $\mathbf u\ge0$, leaving edges of zero capacity unused. For a finite set $P$ of primes, the sum of regions consists of all sums of one vector from each region. Theorem~\ref{thm:layers} gives
\begin{equation}\label{eq:allocation}
 \mathcal C_{\ab}(G)=
 \overline{\bigcup_{\substack{P\ \text{finite}\\
           \mathbf c^{(p)}\ge0,\ \sum_{p\in P}\mathbf c^{(p)}\le\mathbf c}}
            \ \sum_{p\in P}\mathcal L_p(\mathbf c^{(p)})}.
\end{equation}
Indeed, for each converted scheme let $c_e^{(p)}$ be the number of bits used by characteristic $p$ on edge $e$ divided by the duration. Combining the layers of each characteristic and repeating the scheme gives a rate vector in $\mathcal L_p(\mathbf c^{(p)})$. Each region is downward closed, so every rate vector allowed by the coordinatewise lower limits belongs to the closure on the right.

Conversely, fix an allocation and choose a zero-error scheme of duration $T_p$ approaching the desired rates in each prime field. Run each scheme $\lfloor T/T_p\rfloor$ times within a common duration $T$. Edge $e$ carries at most $Tc_e$ bits. Letting $T$ tend to infinity and then approximating the desired rates arbitrarily well gives the sum of the regions. A diagonal choice of schemes gives its closure over all allocations.

If all edges use the same fractions, so that $\mathbf c^{(p)}=\theta_p\mathbf c$ with $\theta_p\ge0$ and $\sum_p\theta_p\le1$, the right side reduces to $\mathcal C_{\mathrm{TS}}(G)$. Indeed, rates scale with capacities, extension-field codes expand over their prime fields, and schemes of the same characteristic can run in succession. Time sharing can change the optimal common rate. The sum rate is linear in the rate vector, so its supremum is unchanged by taking the closed convex hull.

\subsection{A matrix rank-distance bound for vector linear coding}\label{sec:rank-field}

Over a field $\F$, assign a square matrix $A_v$ of common order $u$
to each vertex $v$. Put $d(v,w)=\rank(A_w-A_v)$. With scalar labels
in $\{0,1\}$ this charges exactly the edges crossing a cut. Different vertices may have distance zero. Write $d(e)=d(v,w)$ for an edge $e=\{v,w\}$.

\begin{lemma}\label{lem:rank}
Suppose a vector linear code over $\F$ has joint error probability below $1/2$.
If $b_i$ and $\ell_j$ count the field symbols of message $i$ and
transmission $j$, respectively, then
\begin{equation}\label{eq:rank}
     \sum_i b_i d(s_i,t_i)\ \le\ \sum_j \ell_j d(e(j)).
\end{equation}
\end{lemma}

\begin{proof}
When a linear form travels from $w$ to $v$, we want to record its arrival using at most $d(v,w)$ new dimensions. Take the graph $L_v=\{(z,A_vz):z\in\F^u\}$ of $A_v$. The two graphs agree precisely on the kernel of $A_v-A_w$, so adding $L_v$ to $L_w$ increases the dimension by exactly $\rank(A_v-A_w)$.

Let $K_v$ be the row space of all linear forms in the source coordinates learned so far by $v$. To associate each form with the vertices that know it, put $W=\sum_v L_v\otimes K_v$. Each source coordinate initially occurs only at its own source, so $\dim W^{\rm init}=u\sum_i b_i$. When $v$ receives a row $f$ from $w$,
\begin{equation}\label{eq:rank-increment}
 (z,A_vz)\otimes f=(z,A_wz)\otimes f+(0,(A_v-A_w)z)\otimes f .
\end{equation}
The sender takes linear combinations of known forms, so $f\in K_w$ and the first term already belongs to $W$. The second adds at most $d(w,v)$
dimensions as $z$ varies.

The kernel inclusion in the proof of Theorem~\ref{thm:layers} gives zero-error decoding with the original linear encoding maps. The intersection of $L_v$ and $L_w$ corresponds to $\ker(A_v-A_w)$, so
\begin{equation}\label{eq:graph-dimension}
 \dim(L_v+L_w)=2u-\dim\ker(A_v-A_w)=u+d(v,w).
\end{equation}
A coordinate recovered at $t_i$ lies in $K_{t_i}$, since it vanishes
on the kernel of the observation map. On that source coordinate the
space initially contains exactly $L_{s_i}$ and finally contains
$L_{s_i}+L_{t_i}$. The dimension increase is at least $d(s_i,t_i)$.
These contributions occupy disjoint coordinate blocks. Summing proves
\eqref{eq:rank}.
\end{proof}

Multiply both sides by $\log_2|\F|$ and divide by $T$. The right-hand side is then at most $\sum_e c_e d(e)$. If all source--destination distances equal $\delta>0$, the average rate is at most $\sum_e c_e d(e)/(k\delta)$. We apply the lemma once to the whole network, with no decoding requirement at any intermediate vertex.

\subsection{A common bound for the primary components}\label{sec:rank-groups}
The matrix labels may vary with the prime. Using the full capacity of an edge for each prime would count that capacity repeatedly. The actual numbers of bits transmitted by the components on the edge satisfy a single capacity constraint, so we can weight their sum by the maximum edge length over the primes.

\begin{lemma}\label{lem:abel}
Consider an Abelian group code with joint error probability below $1/2$. Write $S_{i,\ell}$ for the $\ell$-primary subgroup of $S_i$. For each prime $\ell$ dividing some $|S_i|$ or $|U'_j|$, choose vertex matrices $A_v^{(\ell)}$ over $\fin\ell$ and a weight $\lambda_\ell\ge0$. Put $d_\ell(v,w)=\lambda_\ell\rank(A_v^{(\ell)}-A_w^{(\ell)})$. Then
\begin{equation}\label{eq:multi}
 \sum_{i,\ell}d_\ell(s_i,t_i)\log_2 |S_{i,\ell}|
             \le T\sum_e c_e\max_\ell d_\ell(e).
\end{equation}
On edge $e$ the maximum need only range over primes dividing the support size $|U'_j|$ of some transmission on that edge. Take an empty maximum to be zero.
\end{lemma}

\begin{proof}
In the construction of Theorem~\ref{thm:layers}, combine all layers for each prime $\ell$ into one vector linear code over $\fin\ell$. Source $i$ contributes $\log_2|S_{i,\ell}|$ bits to this code. Multiply~\eqref{eq:rank} of Lemma~\ref{lem:rank} by $\lambda_\ell\log_2\ell$ and sum over the primes. Transmission $j$ contributes $\log_2|U'_j|$ bits in total, all at primes dividing $|U'_j|$. Thus the charge on edge $e$ is at most $Tc_e\max_\ell d_\ell(e)$, proving~\eqref{eq:multi}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ag-rank}]
Put $a_i=\inf_p d_p(s_i,t_i)$ and $b_e=\sup_p d_p(e)$. If any $b_e$ is infinite, \eqref{eq:ag-rank} holds trivially. Suppose all $b_e$ are finite.

For any Abelian group coding scheme with joint error probability below $1/2$, decompose each source alphabet as in Lemma~\ref{lem:abel}. Since $|S_i|=\prod_p|S_{i,p}|$, inequality~\eqref{eq:multi} gives
\begin{equation}\label{eq:combined-rank}
 \sum_i a_i\frac{\log_2|S_i|}{T}
 \le \frac{1}{T}\sum_{i,p}d_p(s_i,t_i)\log_2|S_{i,p}|
 \le \sum_e c_e b_e .
\end{equation}
Only finitely many primes contribute to any given scheme, while $a_i$ and $b_e$ are independent of the scheme. For $\mathbf r\in\mathcal C_{\ab}(G)$, the inequality therefore holds throughout a tail of any sequence achieving $\mathbf r$. Since $a_i\ge0$, taking coordinatewise lower limits proves~\eqref{eq:ag-rank}.
\end{proof}

\section{Complementary Matrices and Rate Gaps Across Characteristics}\label{sec:pair}
We seek a protocol that delivers every message over one field while keeping the total transmission length below the sum of the source--destination distances over a family of other fields. A low-rank matrix lets many receivers share a few linear combinations. Each receiver must still cancel the unwanted terms. We pair the sessions and use the paths of the original messages to supply the sums needed for cancellation. This gives the operation $(x,y)\mapsto(x+y,y)$ on many pairs at once. Two rounds of addition, one along columns and one along rows, followed by a single forwarding step per pair, exchange the messages while retaining the saving in total length.

\subsection{A rank condition for a strict rate gap}

The \emph{communication field} is the field over which we execute the scalar linear protocol. We evaluate transmission lengths and source--destination distances over a family of \emph{comparison fields}. A \emph{base protocol} is a fixed finite sequence of transmissions that delivers one symbol per session on every input and admits matrix labels over each comparison field. The labels may depend on the field, but each transmission length and each source--destination distance must be the same throughout the family. Write $D$ for the sum of the source--destination distances and $E$ for the sum of the transmission lengths, counting every use of an edge.

A strict saving $E<D$ gives a rate separation. Give each transmission
its own unit edge. Running the protocol coordinatewise achieves common rate one
in its communication field.
For vector linear codes over a comparison field, \eqref{eq:rank}
bounds the common rate by $E/D$. If all demands have the same distance,
the bound also applies to the average rate.

Suppose $M$ and $Z$ are $n\times n$ matrices, both with unit diagonal,
satisfying
\begin{equation}\label{eq:support}
     b\ne a,\quad M_{ba}\ne0\quad\Longrightarrow\quad Z_{ba}=Z_{ab}=0.
\end{equation}
When $M_{ba}\ne0$ and $b\ne a$, group $a$ must cancel the contribution of group $b$. We want the path carrying that correction to pass from one group to the other without increasing its length. The two zero entries ensure that the group labels have zero product in both orders, as used in Section~\ref{sec:prefix}.

Over a single field their entrywise product is $I_n$, a submatrix
of $M\otimes Z$. Hence $\rank M\cdot\rank Z\ge n$. This is the
rank product bound behind the complementary-graph inequality in
index coding~\cite[Claim~2.5 of the preprint]{ls}. The next result turns a violation
across fields into a communication advantage.

\begin{theorem}\label{thm:pair}
Fix a finite communication field $\F$ and a nonempty family $\mathcal K$ of finite comparison fields. Suppose $M\in\F^{n\times n}$ has rank at most $h$ and for every $K\in\mathcal K$ there is a matrix $Z\in K^{n\times n}$ of rank at most $r$ satisfying
\eqref{eq:support}, with both diagonals one. If $n>hr$, there is a
base protocol with $0<E<D$ in which every demand has the same positive distance.
The construction needs no independent auxiliary messages.
\end{theorem}

\subsection{Complementary matrices from set intersections}\label{sec:matrices}
Alon~\cite[Section~3]{alon} used intersection sizes to construct graphs with low-dimensional representations over different fields. We use the triples from the finite networks of OpenAI~\cite[Section~3]{openai}. Index the rows and columns by the $560$ triples of $[16]$. For
$t=|a\cap b|$ use $F_{ab}=t\bmod 2$ over $\fin2$ and
$G_{ab}=(t-1)/2$ over every field of odd characteristic. For distinct
triples $t$ is $0,1$ or $2$, and exactly one entry vanishes.
Incidence vectors and one constant coordinate give ranks at most
$16$ and $17$. In particular $560>2\cdot16\cdot17$. Protocol A uses $F$ over $\fin2$ for coding and $G$ over every field of odd characteristic for vertex labels. Protocol B reverses their roles, using $G$ over $\fin3$ for coding and $F$ over $\fin2$ for vertex labels. These labels work over every field of characteristic two since field extensions preserve rank.

\paragraph*{Any two distinct primes}
To cover $\fin p$ and $\fin q$ use the subset-incidence method
of~\cite[Section~2.3 of the preprint]{ls}. Take all $(p+1)$-subsets of $[v]$ for large
$v$ and again write $t=|a\cap b|$. Set
\begin{equation}\label{eq:intersection-matrices}
 F_{ab}=t\bmod p,\qquad
 G_{ab}=\frac1p\sum_{j=0}^{p-1}(-1)^{p-1-j}\binom tj .
\end{equation}
Evaluate the binomial coefficients as integers. Only $p$ is inverted
in the comparison fields. For $t\ge1$ the numerator is
$\binom{t-1}{p-1}$ by Pascal's identity. At $t=0$ it is $(-1)^{p-1}$.
For $1\le t<p$ we have $G_{ab}=0$, for $t\in\{0,p\}$ we have $F_{ab}=0$, and at $t=p+1$ we have $F_{aa}=G_{aa}=1$. This proves \eqref{eq:support} and the diagonal conditions in both
directions. The matrix of $\binom tj$ factors through incidence with
$j$-subsets, so the rank product is at most
$v\sum_{j<p}\binom vj=O_p(v^p)$, whereas $n=\binom v{p+1}$.
As in the example, protocol A uses $F$ over $\fin p$ for coding and $G$ in every characteristic other than $p$ for vertex labels. Protocol B uses $G$ over $\fin q$ for coding and $F$ over $\fin p$ for vertex labels.

\subsection{Turning a low-rank factorization into pairwise additions}\label{sec:exchange}

We now prove Theorem~\ref{thm:pair}. In one addition the left path for each $x$ must extract its own $y$ from a linear combination, while the right paths must deliver all the original values of $y$.

\paragraph*{Sharing corrections within a group}
To share one correction across several positions, replace each matrix index by a group of $s$ pairs. Only group sums enter the corrections between groups, so increasing $s$ spreads their cost over more pairs. Put $N=M-I_n$ and $S_b=\sum_{i=1}^s y_{b,i}$. Since $M^\top S-N^\top S=S$, we can write $x_{a,j}+y_{a,j}$ as
\begin{equation}\label{eq:heart}
 x_{a,j}+\underbrace{(M^\top S)_a}_{\text{shared term}}
       -\underbrace{(N^\top S)_a}_{\text{other groups}}
       -\underbrace{(S_a-y_{a,j})}_{\text{same group}} .
\end{equation}
The rank bound lets us send $M^\top S$ in $h$ symbols. All positions in group $a$ share the correction $(N^\top S)_a$ from other groups. We supply it using prefix sums and the complementary suffix sums. The unwanted sum $S_a-y_{a,j}$ within the group depends on $j$, so we let each left path read the other inputs individually.

\paragraph*{Why the paths meet}
Arrange $1,\ldots,s,*$ clockwise in each group. Each stop represents a subset. The right path for $y_i$ grows clockwise from $\{i\}$ to the full set. The left path for $x_j$ starts empty and adds points counterclockwise from the predecessor of $j$, stopping before $j$. For $i\ne j$ both select the clockwise interval $[i,j)$ in opposite orders. The right path leaves $y_i$ there for the left path. Section~\ref{sec:prefix} reroutes some right paths and sends their original values to the start of the left paths.

\paragraph*{Matrix labels}
The length estimate in Section~\ref{sec:reflect} needs $n>2hr$. Tensor powers let us reach this threshold whenever $n>hr$. We have $r\ge2$. Otherwise $Z$ has rank one and unit diagonal, so it has no zero entry. Then~\eqref{eq:support} forces $M=I_n$, contradicting $n>hr$. We may assume $n>2hr$. Otherwise take a fixed $t$ with $(n/(hr))^t>2$, replace $M,Z$ by their $t$th tensor powers and reuse the notation above. A nonzero off-diagonal entry of $M^{\otimes t}$ has a differing coordinate where both corresponding entries of $Z$ vanish. Thus \eqref{eq:support} persists and the rank bounds become $h^t,r^t$.

Let $d_b$ count the nonzeros in row $b$ of $N$ and put $c=\sum_b d_b$. Choose an integer $s>\max_b d_b$ with $s(n-2hr)>2c$. Write $\tau=ns$ for the number of pairs and put $R=rs$. In each comparison field factor $Z_{ab}=f_a p_b$ with a $1\times r$ row $f_a$ and an $r\times1$ column $p_b$. The first tensor factor encodes the zero entries between groups and the second distinguishes positions within a group. Put $Q=I_R$ and label the points in group $b$ by
\begin{equation}\label{eq:prefix-projectors}
 P_{b,i}=(p_b f_b)\otimes(e_i e_i^\top),\qquad
 H_b=\sum_{i=1}^s P_{b,i},\qquad P_{b,*}=Q-H_b ,
\end{equation}
where the $e_i$ are coordinate vectors. Since $f_bp_b=Z_{bb}=1$, the matrix $p_b f_b$ is a rank-one idempotent. The projections onto distinct coordinates have zero product, so the images of the $P_{b,i}$ form a direct sum and $H_b$ is an idempotent of rank $s$. Its complement $P_{b,*}$ has rank $R-s$ and zero product with every $P_{b,i}$ in either order. Thus the label of a subset, defined as the sum of its point labels, has rank equal to the sum of their ranks. Adding a point incurs a length equal to its rank. For $u=(b,i)$ write $P_u=P_{b,i}$. The right path goes from $P_u$ to $Q$ and the left from $0$ to $Q-P_u$, so each has length $R-1$.

\subsection{Sending corrections by a reversible prefix-sum transformation}\label{sec:prefix}
Zhang~\emph{et al.}~\cite[Section~IV-A]{zll} accumulate inputs in an auxiliary register, use the sum, and restore the register. To avoid auxiliary sessions, we let the original message paths carry prefix sums and recover the inputs by subtraction. For each nonzero $N_{ba}$, one right path from group $b$ supplies the same prefix sum to all left paths in group $a$. Vertex $0$ computes the remaining suffix sum.

In group $b$, match the last $d_b$ positions bijectively to the
nonzeros $N_{ba}$, writing $k=k(b,a)$ for the matched position.
Call the remaining positions ordinary. Each matched $y_{b,k}$ sends
a copy to $0$ over a link of length one. Since all positions after a matched position are also matched, $0$ can compute the missing suffix
$S_b-L_{b,k}$ for every matched prefix $L_{b,k}=\sum_{i=1}^k y_{b,i}$.

All right inputs first follow the circle to their respective intervals
$[i,s]=\{i,\ldots,s\}$, retaining the original value at each stop.
Ordinary inputs finish the circle as before. For the position $k$
matched to $N_{ba}$, continue as follows.
\begin{enumerate}
\setlength{\itemsep}{2pt}
\item From $[k,s]$ add $k-1,\ldots,1$. At each $[i,s]$ add the stored
$y_{b,i}$ to the running value. This gives $L_{b,k}$ at $H_b$. The starting value is already $y_{b,k}$, so only the newly visited positions are added.
\item Send the prefix from $H_b$ to $Q-H_a$. By~\eqref{eq:support}, $f_ap_b=Z_{ab}=0$ and $f_bp_a=Z_{ba}=0$. Thus~\eqref{eq:prefix-projectors} gives $H_aH_b=H_bH_a=0$, and $H_a+H_b$ is an idempotent of rank $2s$. Its complement $Q-H_a-H_b$ is the matrix difference for this transmission and has rank $R-2s$.
\item In group $a$ start at $\{*\}$ and add $1,\ldots,s$, keeping the
prefix unchanged. Every left path $j$ visits $\{*,1,\ldots,j-1\}$
just after adding $*$ and can read this prefix there.
\end{enumerate}
The route costs $(s-k)+(k-1)+(R-2s)+s=R-1$, just as before.
At $Q$, the ordinary values give the first partial sum. Successive differences then recover all the matched inputs.

Now $Q$ sends $h$ symbols to $0$ determining $M^\top S$ by a rank
factorization, padding with zeros if necessary. Run the left paths.
Start position $(a,j)$ with $x_{a,j}+(M^\top S)_a$ and implement
the two subtractions in \eqref{eq:heart}.
\begin{itemize}
\setlength{\itemsep}{2pt}
\item For each $N_{ba}\ne0$, subtract $N_{ba}(S_b-L_{b,k})$ at $0$
and $N_{ba}L_{b,k}$ immediately after adding $*$, where $k=k(b,a)$. For example, if $s=5$ and $k(b,a)=4$, each left path in group $a$ subtracts $N_{ba}y_{b,5}$ at $0$ and $N_{ba}L_{b,4}$ at the meeting point, for a total of $N_{ba}S_b$. The same prefix sum $L_{b,4}$ also lets $Q$ recover $y_{b,5}=L_{b,5}-L_{b,4}$.
\item For $i\ne j$ subtract $y_{a,i}$ once, at $0$ for matched positions
and at the circular intersection for ordinary positions.
\end{itemize}
Thus $Q-P_{a,j}$ obtains $x_{a,j}+y_{a,j}$ and $Q$ retains all $y$.
The total cost is
\begin{equation}\label{eq:add}
       2\tau(R-1)+hR+c .
\end{equation}
The only transmissions beyond the two sets of paths are the $h$
symbols from $Q$ to $0$ and the $c$ copies sent to $0$. Every symbol
originates in the $2\tau$ inputs. In particular, the prefix paths
create no additional unicast demands.

Throughout, a prescribed meeting can use separate ports linked
at distance zero. We use the stated subset identities to choose these
connections. Accidental equality of two labels in one field never
changes the wiring.

\subsection{Matching the two additions and preserving source--destination distances}\label{sec:reflect}
The first addition gives $x+y$ on the left and $y$ on the right. Reverse the roles, negate $y$ locally, and apply the second addition to $(-y,x+y)$. The right side now has $x$. Forwarding $x$ to the left lets it recover $y$ by subtraction.

Joining the two additions directly gives very short source--destination distances. At position $u$, the first addition has input labels $0,P_u$ and output labels $Q-P_u,Q$. Replacing each label $T$ in the second addition by $Q-T$ gives exactly the required input labels $Q,Q-P_u$ and preserves all internal transmission lengths. But $x$ now travels from $0$ to $P_u$ and $y$ from $P_u$ to $0$. Both distances are only one.

To make the contributions to the end-to-end distance add, arrange $\tau^2$ input pairs in a square and perform the additions along columns and rows. Each direction uses a separate tensor factor, with a common rank-one label at the join. For cell $(u,v)$ put
\begin{equation}\label{eq:cell-labels}
       P=P_u\otimes P_v,\quad A=Q\otimes P_v,\quad B=P_u\otimes Q .
\end{equation}
Run one addition in each column $v$, replacing every label $T$ by
$(T-Q)\otimes P_v$. Then run one in each row $u$, replacing $T$
by $-P_u\otimes T$. These changes preserve all internal lengths
because the extra tensor factor has rank one. Table~\ref{tab:join}
shows the matching ports.

\begin{table}[htbp]
\centering\small
\caption{Values and labels at one cell. The row addition reads
the right port first and the left port second.}\label{tab:join}
\medskip
\renewcommand{\arraystretch}{1.08}
\begin{tabular}{@{}lcc@{\hspace{2.5em}}cc@{}}
\toprule
 &\multicolumn{2}{c}{Left}&\multicolumn{2}{c}{Right}\\
\cmidrule(lr){2-3}\cmidrule(lr){4-5}
 & Value & Label & Value & Label\\
\midrule
Input & $x$ & $-A$ & $y$ & $P-A$\\
After column addition & $x+y$ & $-P$ & $y$ & $0$\\
After row addition & $x+y$ & $-B$ & $x$ & $P-B$\\
\bottomrule
\end{tabular}
\end{table}

The column outputs at $-P,0$ coincide with the row inputs in reverse
order. After the row addition, transmitting $x$ from $P-B$ to $-B$
costs one. The left side obtains $y$ by subtraction.

In particular, the two sessions run from $-A$ to $P-B$ and from $P-A$ to $-B$. The four ports need not coincide in pairs. The two demand differences are $A-B+P$ and $A-B-P$. Since $AB=BA=P$,
the idempotents $A-P,B-P,P$ have pairwise zero products and ranks
$R-1,R-1,1$. Both source--destination distances are therefore $\delta=2R-1$, also
in characteristic two. There are $m=2\tau^2$ sessions.
By \eqref{eq:add},
\begin{align}
 D-E&=2\tau^2(2R-1)-2\tau[2\tau(R-1)+hR+c]-\tau^2 \notag\\
    &=\tau\,[s(n-2hr)-2c]>0.\label{eq:saving}
\end{align}
All stages run in order and every length is independent of the
comparison field. This proves Theorem~\ref{thm:pair}.\hfill$\square$

\paragraph*{A finite choice}
For the triples in Section~\ref{sec:matrices}, the two row counts are
$3\binom{13}{2}=234$ and $\binom{13}{3}+3\cdot13=325$.
With $s=23000$ the bracket in \eqref{eq:saving} is respectively
$105920$ and $4000$. This choice illustrates the size cost of
using only the requested messages. From here on, only the strict inequality
$E<D$ and the common distance $\delta$ will matter.

\section{Gap Amplification on an Integer Grid}\label{sec:grid}
A protocol can carry its own transmissions recursively if we treat each transmission as a new unicast demand. The endpoints of these transmissions must coincide with the sources and destinations in the next layer. At the same time, both transmission lengths and source--destination distances must multiply across layers for the rate bound to improve. We align the endpoints by translation on an integer grid and take tensor products of the displacements. Each layer then contributes a factor $E/D$ to the ratio of total transmission length to total demand distance, with a bounded factor for the grid boundary.

\subsection{Matching endpoints across two layers}
Fix a finite protocol that transmits $w$ symbols in a prescribed order and delivers one symbol per session for $m$ sessions. All inputs and transmissions use the same finite alphabet of size at least two, and the protocol is correct on every input. In Fig.~\ref{fig:placement}, $m=2$ and $w=3$. Run the protocol on each column, grouping the symbols sent at step $j$ into row $j$. Applying the same protocol to each row gives four session index pairs and nine transmission index pairs. Each individual session or transmission also requires a starting point on the grid.

\begin{figure}[!htb]
\centering
\begingroup
\renewcommand{\baselinestretch}{1}\selectfont
\begin{tikzpicture}[paperfig,
 cmark/.style={draw=fBlue,line width=1.35pt},
 rmark/.style={draw=fRed,line width=1.35pt,dash pattern=on 4.4pt off 2.8pt,
   preaction={draw=white,solid,line width=1.08pt}},
 mline/.style={draw=black,line width=.47pt}]
\path (0,0) rectangle (16.30,5.02);
\newcommand{\mgrid}[3]{%
 \foreach \i in {0,...,#1} \draw[mline] (0,\i)--(#2,\i);
 \foreach \j in {0,...,#2} \draw[mline] (\j,0)--(\j,#1);
 \foreach \i in {1,...,#1} \foreach \j in {1,...,#2}{
  \node at (\j-.5,\i-.5) {$#3_{\i\j}$};}}
\node[fhead] at (2.49,.28) {Source messages $X$};
\node[fhead] at (8.14,.28) {Intermediate symbols $Y$};
\node[fhead] at (13.79,.28) {Transmitted symbols $Z$};
\begin{scope}[shift={(1.25,1.31)},x=1.24cm,y=-.82cm]
 \mgrid{2}{2}{x}
 \draw[cmark] (0,0) rectangle (1,2);
\end{scope}
\begin{scope}[shift={(6.9,.9)},x=1.24cm,y=-.82cm]
 \mgrid{3}{2}{y}
 \draw[cmark] (0,0) rectangle (1,3);
 \draw[rmark] (-.052,1) rectangle (2.052,2);
\end{scope}
\begin{scope}[shift={(11.93,.9)},x=1.24cm,y=-.82cm]
 \mgrid{3}{3}{z}
 \draw[rmark] (-.052,1) rectangle (3.052,2);
\end{scope}
\draw[farr,draw=fBlue,line width=1.15pt] (3.98,2.13)--(6.56,2.13)
 node[midway,above=4pt,fhead] {By column}
 node[midway,below=5pt] {Fix column $l$};
\draw[farr,draw=fRed,line width=1.15pt] (9.63,2.13)--(11.64,2.13)
 node[midway,above=4pt,fhead] {By row}
 node[midway,below=5pt] {Fix row $j$};
\draw[fguide] (0,3.90)--(16.30,3.90);
\node[anchor=west] at (0,4.70) {Total length};
\foreach \x/\len in {2.49/{D^2},8.14/{ED},13.79/{E^2}}
  \node at (\x,4.70) {$\len$};
\foreach \a/\b/\c in {3.98/6.56/fBlue,9.63/11.64/fRed}
  \draw[farr,draw=\c] (\a,4.70)--(\b,4.70)
    node[midway,above=1.2pt] {$\times\, E/D$};
\end{tikzpicture}
\endgroup
\caption{\textbf{How two layers of coding amplify the gap.} The first column (solid outline) and the second row (dashed outline) meet at $y_{21}$. This symbol is the second transmission of column~1 and the first input to row~2. In the original protocol, $D$ is the sum of the source--destination distances and $E$ is the sum of the transmission lengths. The totals shown are per starting point.}\label{fig:placement}
\end{figure}

For example, the senders of $y_{21}$ and $y_{22}$ must serve as the two sources in the second row, and their receivers must be the corresponding destinations. Translating a protocol can align one pair of endpoints. To align all pairs at once, each transmission must have the displacement of the corresponding demand, and we must group symbols that require the same translation.

\subsection{Displacements of demands and transmissions in two layers}

For a protocol on a vertex set $\mathcal V$, choose an origin $o$ and put $d=|\mathcal V|-1$. Set $p_o=0$ and use the standard basis of $\Z^d$ for the other $p_v$. With this choice, any assignment of vertex matrices, translated to vanish at $o$, extends uniquely to an additive map on $\Z^d$. We can therefore build the grid before choosing a comparison field or matrix labels. Discard local transmissions and write
\begin{equation}\label{eq:displacements}
 a_i=p_{t_i}-p_{s_i}\quad(1\le i\le m),\qquad
 b_j=p_{v_j}-p_{u_j}\quad(1\le j\le w)
\end{equation}
for its demand and transmission displacements, where step $j$ sends from $u_j$ to $v_j$. The index $j$ records the occurrence of a transmission even when several steps have the same endpoints.

We now realize the row and column construction of Fig.~\ref{fig:placement}. For two factors the vertices are integer matrices. We identify a tensor of vectors with its array of entries. The session indexed by $(i,l)$ with starting point $g$ has destination $g+a_i\otimes a_l$.

For column $l$ of messages $x_{il}$, apply the finite protocol with vertex $v$ at $z+p_v\otimes a_l$. Placing the source of session $i$ at $g$ determines the translation
\begin{equation}\label{eq:column-shift}
                       z=g-p_{s_i}\otimes a_l .
\end{equation}
The destination then has the required position. At step $j$ the sender of $y_{jl}$ is at $g'=z+p_{u_j}\otimes a_l$ and the receiver at $g'+b_j\otimes a_l$.

For row $j$, apply the same protocol with vertex $v$ at $z'+b_j\otimes p_v$. Its session $l$ has precisely the displacement $b_j\otimes a_l$ of the preceding transmission. Taking $z'=g'-b_j\otimes p_{s_l}$ identifies the two sources and hence the two destinations. The resulting transmissions have displacements $b_j\otimes b_f$. All columns reach step $j$ before we apply the code to row $j$.

Figure~\ref{fig:adjacent-copies} shows how the pairing changes from step to step. In (a), the protocol forwards its first message from $A$ through $B$ to $C$, then sends the second from $B$ to $D$. We call one execution of the protocol for a given $(j,z')$ a \emph{row call}. For column translations $c_1,c_2$, the two copies share a row call at step~$j$ precisely when
\[
   c_2-c_1=p_{u_j}\otimes(a_1-a_2)+b_j\otimes(p_B-p_A).
\]
With $A$ as the origin, the term $p_C\otimes p_B$ occurs only at step~2 and $p_D\otimes p_B$ only at step~3. The three right-hand sides are therefore distinct. Choose $c_2-c_1$ to match step~2. The two highlighted transmissions in (a) then become the two demands of a single row call in (b).

Write $z_{jf}$ for transmission $f$ of row~$j$. In the shared call, $z_{21}$ and $z_{22}$ carry $y_{21}$ from $B$ through $P_2$ to $C$, and $z_{23}$ carries $y_{22}$ directly from $P_2$ to $Q_2$. Thus $P_2$ is the relay for $y_{21}$ and the source of $y_{22}$.

At steps 1 and 3, each copy pairs with a different neighbor. In (c), primes mark the two calls that pair transmissions from column~2 with the demands $U_1\to V_1$ and $U_3\to V_3$ from neighboring copies of column~1. The six transmissions in (a) thus require five row calls, each using three edges. The nine entries of $Z$ in Fig.~\ref{fig:placement} count transmission index pairs. For example, $z_{13}$ and $z'_{13}$ have the same index pair but start at $P_1$ and $A'$, respectively. The five calls in (c) use fifteen distinct edges.

\begin{figure}[!htb]
\centering
\begingroup
\renewcommand{\baselinestretch}{1}\selectfont
\begin{tikzpicture}[paperfig,
 every node/.style={font=\normalfont\scriptsize,text=black,inner sep=.6pt,outer sep=0pt},
 panel/.style={font=\normalfont\small\bfseries},
 port/.style={circle,draw=black,fill=white,minimum size=4.38mm,inner sep=0pt,line width=.55pt},
 core/.style={port,line width=.8pt},
 farr/.style={draw=black,line width=.59pt,-{Stealth[length=3.55pt,width=3.35pt]}},
 demand/.style={farr,dash pattern=on 4pt off 2.3pt},
 inter/.style={farr,dash pattern=on .95pt off 1.75pt},
 traceA/.style={draw=fRed,line width=1.26pt,-{Stealth[length=4.65pt,width=4.2pt]}},
 traceB/.style={draw=fBlue,line width=1.26pt,
   -{Stealth[length=3.9pt,width=4.2pt] Stealth[length=3.9pt,width=4.2pt]}},
 rowA/.style={inter,draw=fRed,line width=.8pt,dash pattern=on .98pt off 1.88pt},
 rowB/.style={inter,draw=fBlue,line width=.8pt,dash pattern=on .98pt off 1.88pt,
  -{Stealth[length=3.4pt,width=3.35pt] Stealth[length=3.4pt,width=3.35pt]}},
 keylabel/.style={font=\normalfont\small},
 medium/.style={font=\normalfont\footnotesize}]
\path[use as bounding box] (-.01,0) rectangle (16.31,7.45);
\draw[fguide] (6.12,.04)--(6.12,6.68);
\node[panel] at (2.94,.21) {(a)\enspace Step 2 in two column copies};
\node[port] (a1) at (.27,1.48) {$A$};
\node[core] (b1) at (1.41,1.48) {$B$};
\node[core] (c1) at (2.55,1.48) {$C$};
\node[port] (d1) at (1.41,2.58) {$D$};
\draw[demand] (a1) to[out=48,in=132] node[above=1.5pt] {$x_{11}$} (c1);
\draw[demand] (b1) to[out=-29,in=29] node[right=2.2pt] {$x_{21}$} (d1);
\draw[farr] (a1)--node[below=1.5pt] {$y_{11}$} (b1);
\draw[traceA] (b1)--node[below=2pt,pos=.675,medium] {$y_{21}$} (c1);
\draw[farr] (b1)--node[left=2pt] {$y_{31}$} (d1);
\node[medium] at (1.41,3.07) {Column 1};
\node[port] (a2) at (3.35,1.48) {$A'$};
\node[core] (b2) at (4.49,1.48) {$P_2$};
\node[core] (c2) at (5.63,1.48) {$Q_2$};
\node[port] (d2) at (4.49,2.58) {$D'$};
\draw[demand] (a2) to[out=48,in=132] node[above=1.5pt] {$x_{12}$} (c2);
\draw[demand] (b2) to[out=-29,in=29] node[right=2.2pt] {$x_{22}$} (d2);
\draw[farr] (a2)--node[below=1.5pt] {$y'_{12}$} (b2);
\draw[traceB] (b2)--node[below=2pt,pos=.675,medium] {$y_{22}$} (c2);
\draw[farr] (b2)--node[left=2pt] {$y'_{32}$} (d2);
\node[medium] at (4.49,3.07) {Column 2};
\draw[fguide] (0,3.39)--(5.85,3.39);
\node[panel] at (2.94,3.76) {(b)\enspace The shared call for row 2};
\node[core,medium] (L) at (1.22,5.21) {$B$};
\node[core,medium] (M) at (2.94,5.21) {$P_2$};
\node[core,medium] (R) at (4.66,5.21) {$C$};
\node[core,medium] (N) at (2.94,6.42) {$Q_2$};
\draw[rowA] (L) to[out=38,in=142] node[above=1.8pt,keylabel] {$y_{21}$} (R);
\draw[rowB] (M) to[out=-25,in=25] node[right=2pt,keylabel] {$y_{22}$} (N);
\draw[traceA] (L)--node[below=1.5pt,keylabel] {$z_{21}$} (M);
\draw[traceA] (M)--node[below=1.5pt,pos=.66,keylabel] {$z_{22}$} (R);
\draw[traceB] (M)--node[left=2pt,keylabel] {$z_{23}$} (N);
\node[panel] at (11.32,.21) {(c)\enspace Five row calls on the grid};
\begin{scope}[shift={(6.49,.50)},x=.60cm,y=-.60cm,
  every node/.style={font=\normalfont\footnotesize,text=black,inner sep=.55pt,outer sep=0pt},
  port/.append style={minimum size=4.55mm},
  core/.append style={font=\normalfont\small,minimum size=5.1mm}]
\node[core] (B) at (3.99,3.35) {$B$};
\node[core] (P2) at (9.93,3.35) {$P_2$};
\node[core] (C) at (15.54,3.35) {$C$};
\node[core] (Q2) at (9.93,9.45) {$Q_2$};
\node[port] (A) at (1.50,.95) {$A$};
\node[port] (P1) at (1.50,3.35) {$P_1$};
\node[port] (Q1) at (1.50,5.73) {$Q_1$};
\node[port] (P3) at (3.99,6.95) {$P_3$};
\node[port] (D) at (3.99,9.50) {$D$};
\node[port] (Q3) at (1.50,7.62) {$Q_3$};
\node[port] (U1) at (7.13,4.72) {$U_1$};
\node[port] (As) at (8.20,6.98) {$A'$};
\node[port] (V1) at (7.13,9.24) {$V_1$};
\node[port] (U3) at (13.28,9.10) {$U_3$};
\node[port] (V3) at (15.48,9.10) {$V_3$};
\node[port] (Ds) at (15.48,5.79) {$D'$};
\draw[demand] (A.18) .. controls (6.65,-.1) and (14.60,-.2) .. node[above=2.1pt,pos=.51] {$x_{11}$} (C.99);
\draw[demand] (B.-18) .. controls (6.49,4.35) and (6.49,8.5) .. node[left=1.7pt,pos=.50] {$x_{21}$} (D.18);
\draw[demand] (As) to[out=-86,in=172] node[right=2.3pt,pos=.38] {$x_{12}$} (Q2);
\draw[demand] (P2.-10) .. controls (13.35,3.65) and (15.53,4.08) .. node[above=4.86pt,pos=.642] {$x_{22}$} (Ds.88);
\draw[rowA] (B) to[out=35,in=145] node[above=1.7pt,keylabel] {$y_{21}$} (C);
\draw[rowB] (P2) to[out=-73,in=69] node[right=2.3pt,keylabel,pos=.69] {$y_{22}$} (Q2);
\draw[traceA] (B)--node[above=1.9pt,keylabel] {$z_{21}$} (P2);
\draw[traceA] (P2)--node[above=1.9pt,keylabel] {$z_{22}$} (C);
\draw[traceB] (P2)--node[left=1.75pt,keylabel,pos=.65] {$z_{23}$} (Q2);
\draw[inter] (A) to[out=-2,in=92] node[right=4.4pt,pos=.57] {$y_{11}$} (B);
\draw[inter] (P1) to[out=-138,in=138] node[left=1.65pt] {$y_{12}$} (Q1);
\draw[farr] (A)--node[left=1.6pt] {$z_{11}$} (P1);
\draw[farr] (P1)--node[above=1.6pt] {$z_{12}$} (B);
\draw[farr] (P1)--node[right=1.6pt] {$z_{13}$} (Q1);
\draw[inter] (B) to[out=-61,in=61] node[left=1.46pt,pos=.44] {$y_{31}$} (D);
\draw[inter] (P3) to[out=-129,in=-29] node[below=2.8pt,pos=.64] {$y_{32}$} (Q3);
\draw[farr] (B)--node[left=1.45pt] {$z_{31}$} (P3);
\draw[farr] (P3)--node[left=1.8pt,pos=.70] {$z_{32}$} (D);
\draw[farr] (P3)--node[above=3.2pt] {$z_{33}$} (Q3);
\draw[inter] (U1) to[out=-116,in=116] node[right=1.65pt] {$y'_{11}$} (V1);
\draw[inter] (As) to[out=111,in=-146] node[above=6.9pt,pos=.58,xshift=-2.3pt] {$y'_{12}$} (P2);
\draw[farr] (U1)--node[left=1.95pt] {$z'_{11}$} (As);
\draw[farr] (As)--node[left=1.95pt] {$z'_{12}$} (V1);
\draw[farr] (As)--node[right=2.8pt,pos=.35] {$z'_{13}$} (P2);
\draw[inter] (U3) to[out=-45,in=225] node[below=1.45pt] {$y'_{31}$} (V3);
\draw[inter] (P2) to[out=-35,in=174] node[below=2.1pt,pos=.80] {$y'_{32}$} (Ds);
\draw[farr] (U3)--node[right=4.05pt,pos=.30] {$z'_{31}$} (P2.-56);
\draw[farr] (P2)--node[below=5.55pt,pos=.76] {$z'_{32}$} (V3);
\draw[farr] (P2)--node[above=3.35pt,pos=.59] {$z'_{33}$} (Ds);
\end{scope}
\draw[fguide] (0,6.86)--(16.30,6.86);
\foreach \x/\style/\labeltext in {
 .15/demand/{Original demand},3.55/inter/{Intermediate demand},
 7.46/farr/{Transmission},10.42/traceA/{$y_{21}$ via $z_{21},z_{22}$},13.75/traceB/{$y_{22}$ via $z_{23}$}}{
  \draw[\style] (\x,7.19)--++(.72,0) node[right=2.5pt,medium] {\strut\labeltext};
}
\end{tikzpicture}
\endgroup
\caption{\textbf{From two column transmissions to one row call.} The highlighted transmissions in (a) become the two dotted demands in (b). Red arrows with a single tip trace $y_{21}$, and blue arrows with two tips trace $y_{22}$. Of the five calls in (c), only the highlighted call serves both copies in (a). Each solid arrow in (c) represents a distinct undirected edge of unit capacity.}\label{fig:adjacent-copies}
\end{figure}

\subsection{Scheduling the layers on a finite grid}
Each layer replaces one demand displacement by a transmission displacement. All coordinates of these displacements and their tensor products belong to $\{-1,0,1\}$. As~\eqref{eq:sender-position} shows, the new sender is at most one step from the current starting point in each coordinate. It therefore suffices to extend each side of the grid by one at each layer.

For a depth $H\ge1$, set $n=d^H$. For an integer $L\ge1$ put
\begin{equation}\label{eq:grid-box}
 B_r=\{-r,\ldots,L-1+r\}^{n},\qquad
 a_{\mathbf i}=\bigotimes_{r=1}^H a_{i_r},\qquad
 b_{\mathbf j}=\bigotimes_{r=1}^H b_{j_r}.
\end{equation}
At each $g\in B_0$ give each demand word $\mathbf i\in[m]^H$ an independent input with destination $g+a_{\mathbf i}$. At each $g\in B_H$ give each transmission word $\mathbf j\in[w]^H$ one undirected unit edge between $g$ and $g+b_{\mathbf j}$. Keep multiplicities, including opposite orientations. The vertices are the grid points used by the construction, all in $B_{H+1}$.

\begin{lemma}\label{lem:schedule}
If the finite protocol delivers one symbol per demand on every input, the grid does so with at most one symbol per physical edge.
\end{lemma}
\begin{proof}
Different recursive calls may share a vertex, but no two may use the same edge. A starting point and a full sequence of transmission indices specify an edge. After $r-1$ factors, fix the prefix of $r-1$ transmission indices. We maintain the following invariant. For each $g\in B_{r-1}$ and each remaining word $(i_r,\ldots,i_H)$ \textbf{the start and the remaining word together specify at most one demand.} This holds initially.

For each fixed suffix $(i_{r+1},\ldots,i_H)$ put
\begin{equation}\label{eq:layer-map}
 U(x)=b_{j_1}\otimes\cdots\otimes b_{j_{r-1}}
             \otimes x\otimes a_{i_{r+1}}\otimes\cdots\otimes a_{i_H}.
\end{equation}
For $i=i_r$, the translation $z=g-U(p_{s_i})$ places vertex $v$ at $z+U(p_v)$. Thus session $i$ starts at $g$ and ends at $g+U(a_i)$. For fixed $i$, distinct starts give distinct translations. Apply the protocol for each translation that occurs, setting unused inputs to zero (a fixed symbol for a general alphabet).

Collect the demands generated at step $j$ across all translations and suffixes. Each sender knows its symbol from its inputs and earlier receptions. Its position is
\begin{equation}\label{eq:sender-position}
               g'=z+U(p_{u_j})=g+U(p_{u_j}-p_{s_i})
\end{equation}
for any session $i$ determining this translation. Each coordinate changes by at most one, so $g'\in B_r$. The prefix and suffix determine $U$. Once $j$ is fixed, adding the same vector $U(p_{u_j})$ to each $z$ gives distinct senders $g'$ for distinct translations. Hence the new demands with displacement $U(b_j)$ satisfy the invariant for the extended prefix. Deliver all of them recursively before step $j+1$. When all $H$ indices are fixed, they and the starting point specify a unique physical edge. The invariant ensures that each such edge is used at most once. The protocol works on every input, so the symbols in a recursive call need not be independent. If the protocol is linear, zero padding and composition preserve linearity.
\end{proof}

\subsection{Multiplicativity of the matrix rank distance}
\begin{theorem}\label{thm:grid}
Suppose a finite protocol has total source--destination distance $D>0$ and total transmission length $E$ under a rank assignment over a comparison field. The grid is independent of the labeling. On this grid, every vector linear code over the comparison field with error probability below $1/2$ has common rate at most
\begin{equation}\label{eq:grid-bound}
             \left(1+\frac{2H}{L}\right)^n(E/D)^H.
\end{equation}
If all source--destination pairs have the same distance $\delta>0$, the bound holds for the average rate as well. In particular, taking $L=2Hn$ gives a factor at most $\mathrm e$ before $(E/D)^H$ and $a=m^H L^n$ sessions with $\log a\le\exp(O(H))$, where the implicit constant depends only on $m,d$ of the fixed protocol.
\end{theorem}
\begin{proof}
For the chosen field define an additive map on the grid by specifying it on the standard basis:
\begin{equation}\label{eq:tensor-labels}
 p_{v_1}\otimes\cdots\otimes p_{v_H}\longmapsto
 (A_{v_1}-A_o)\otimes\cdots\otimes(A_{v_H}-A_o),\qquad v_i\ne o .
\end{equation}
Use the image of each grid point as its matrix label. Integer coefficients act by repeated addition in the field. Along $a_{\mathbf i}$ the difference is the tensor product of the corresponding demand differences, with rank equal to the product of their ranks. The same holds along $b_{\mathbf j}$. Summing over words and starts gives
\begin{equation}\label{eq:grid-totals}
       \text{total source--destination distance}=L^n D^H,\qquad
       \text{total edge length}=(L+2H)^n E^H .
\end{equation}
Apply Lemma~\ref{lem:rank} to an arbitrary linear code on the entire grid. Each source--destination distance is $\delta^H$ in the equal-distance case. Finally $(1+1/n)^n\le\mathrm e$ and $\log a=H\log m+d^H\log(2Hd^H)$.
\end{proof}
The protocols of Theorem~\ref{thm:pair} have equal source--destination distances, so the bound also controls the average rate. For unequal distances, the proof of Theorem~\ref{thm:amplify} selects a group of sessions with equal distances to bound both the common rate and the sum rate.
\subsection{Other distances and alphabet normalization}\label{sec:other}
The construction above uses only the displacements. Its analysis separates into two requirements. The distance must bound the rates of the competing codes, and it must be possible to assign distances on the grid that multiply on the displayed displacements. For example, the latter requirement holds if labels lie in Abelian groups with translation-invariant pseudometrics and one can form a product of labels, additive in each argument, with
\begin{equation}\label{eq:norm-product}
              |x\boxtimes y|=|x|\,|y|,\qquad |x|=d(x,0).
\end{equation}
Here the output may be in a larger label space of the same family. Use the iterated product in the basis assignment in Theorem~\ref{thm:grid}. Additivity expands each displacement, and the product rule gives the two totals.

\paragraph*{Fractional routing} For any finite pseudometric space, the map $v\mapsto(d(v,u))_u$ preserves all pairwise distances under the supremum norm. The triangle inequality gives one direction and coordinate $u=v$ gives the other. Arrays with the supremum norm satisfy the product rule by taking outer products. Charging each path at least the distance of its endpoints bounds a fractional flow. Thus any strict distance saving can be repeated against routing. Rank distances have the additional property of bounding vector linear codes over the field of the labels.

\paragraph*{Reduction to a common alphabet}
Suppose a zero-error coding scheme of duration $T$ achieves a rate vector infeasible for fractional routing. By the path-flow duality used in Section~\ref{sec:upper}, there are nonnegative edge lengths $l_e$ with shortest-path distances $d$ such that
\begin{equation}\label{eq:weighted-gap}
 \sum_i d(s_i,t_i)\log_2|S_i|
 > T\sum_e c_e l_e
 \ge \sum_j d(e(j))\log_2|U_j|,
\end{equation}
where $d(e)$ denotes the distance between the endpoints of $e$. The last step uses $d(e)\le l_e$ and the shared capacity constraint. If the scheme's common rate exceeds the bound given by a matrix rank distance $d$, the same inequalities hold with $l_e=d(e)$.

Run $b$ copies in parallel. Replace source $i$ by $\lfloor b\log_2|S_i|\rfloor$ independent bits with the same endpoints, injecting their strings into $S_i^b$. Send the joint symbol at step $j$ as $\lceil b\log_2|U_j|\rceil$ successive bits. The receiver recovers the symbol before the next step, and each destination inverts the source injection after decoding. Rounding costs at most $\sum_i d(s_i,t_i)+\sum_j d(e(j))$ in total, whereas the strict gap grows linearly in $b$. For sufficiently large $b$, taking one session per input bit and one unit edge per transmitted bit gives a binary protocol with $E<D$ to which the grid construction applies.

\subsection{Proof of the unified amplification theorem}\label{sec:amplification-proof}
The symbols in a recursive call can be correlated, so we need a finite protocol that works on every input. For general network coding, we first give the conversion from vanishing to zero error shared by the two simulations below.

\paragraph*{Batch simulation}
Suppose that a batch takes $s$ steps, with $s$ independent of the repetition count $b$. The sources are independent and uniform, the joint error probability $\varepsilon_b$ tends to zero, and edge $e$ carries at most $bT'c_e+o(b)$ bits per batch. To apply the capacity-region equality of Langberg and Effros~\cite[Corollary~2 of the preprint]{le-undirected} for undirected networks, we need to turn the capacity constraint for an entire batch into a constraint for each round while preserving rates.

Stagger $J$ independent batches, scheduling step $j$ of batch $h$ in round $h+j-1$. This preserves the order within each batch and places each step at most once in a round. Thus no edge carries more bits in a round than in a full batch, and we can take the inner blocklength to be $bT'+o(b)$. The schedule takes $J+s-1$ rounds. Let $J$ grow slowly enough with $b$ that $J\varepsilon_b\to0$. The joint error probability vanishes and $J/(J+s-1)\to1$. If source alphabet sizes must be powers of two, restrict each source's joint alphabet to a subset of the largest possible power-of-two size. Averaging over independent uniform choices of the subsets gives a choice with no increase in error and a loss of at most one bit per source. By the cited equality, zero-error schemes can approach the limiting rates arbitrarily closely. Serializing the transmissions within each round gives a scheme in the model of Section~\ref{sec:model}.

\begin{proof}[Proof of Theorem~\ref{thm:amplify}]
In the first case, choose $r<R_X(G)$ with $r>R_{\mathrm{route}}(G)$. In the second, choose $r<R_X(G)$ with $r\sum_i d(s_i,t_i)>\sum_e c_e d(e)$. In both cases we first obtain a finite zero-error scheme in $X$ with every session rate above $r$.

\emph{Retaining the common-rate gain with zero error.}
Under zero error this follows from the definition of achievability. For vector linear coding over $\mathbb K$, once the joint error probability is below $1/2$, the kernel inclusion in the proof of Lemma~\ref{lem:rank} gives zero-error linear decoders over $\mathbb K$ with the original encoding maps.

For general network coding, take a sequence of schemes with vanishing error and all coordinatewise lower limits above $r$. Fix a scheme of duration $T$ and joint error probability $\varepsilon$ and run $b$ independent copies. With the preliminary estimate $\widehat W_i$ as side information at the destination, Slepian--Wolf coding~\cite{ct} lets each source send $bH(W_i\mid\widehat W_i)+o(b)$ additional bits along a fixed path so that the joint error probability tends to zero as $b$ grows. Fano's inequality gives
\begin{equation}\label{eq:fano-cost}
 H(W_i\mid\widehat W_i)\le 1+\varepsilon\log_2|S_i|.
\end{equation}
For the fixed network, the cut at each source bounds $\log_2|S_i|/T$ along the sequence. Let $P_i$ be the path used for the extra bits from source $i$ and put
\begin{equation}\label{eq:path-overhead}
 \Delta_T=\max_e \frac{1}{c_e}\sum_{i:\,e\in P_i}H(W_i\mid\widehat W_i).
\end{equation}
Thus $\Delta_T/T\to0$. Group the $b$ transmissions at each step into one, and likewise group the extra bits on each hop of each path. The number of steps is independent of $b$. Each batch uses at most $b(T+\Delta_T)c_e+o(b)$ bits on edge $e$. Taking $T'=T+\Delta_T$ in the simulation above gives rates approaching
\begin{equation}\label{eq:corrected-rate}
 \frac{\log_2|S_i|}{T+\Delta_T}
\end{equation}
for session $i$. For a scheme far enough along the original sequence, all these limits exceed $r$. We can therefore choose a finite zero-error scheme in which every session still has rate greater than $r$.

\emph{Normalization and amplification.}
Use the shortest-path distance from path-flow duality in the first case and the given matrix rank distance over $\mathbb F$ in the second. For general network coding, the common-alphabet reduction above gives a binary protocol with $E<D$. For vector linear coding over $\mathbb K$, choose bases over $\mathbb K$ for all alphabets, treat each source coordinate as a session, and transmit each vector one coordinate at a time. Then
\begin{equation}\label{eq:normalized-lengths}
 D=\sum_i d(s_i,t_i)\dim_{\mathbb K}S_i,\qquad
 E=\sum_j d(e(j))\dim_{\mathbb K}U_j .
\end{equation}
Dividing the distance inequality before normalization by $\log_2|\mathbb K|$ gives $E<D$, and all operations remain linear over $\mathbb K$.

Put $\rho=E/D$. At least one source--destination pair has positive distance and must be connected by a transmission path for correct decoding, so $0<\rho<1$. Let $m$ be the number of sessions after normalization. Take $n=(|\mathcal V|-1)^H$ and $L=2Hn$ and construct the depth-$H$ grid $G_H$. If the grid is disconnected, choose one vertex in each component, translate all labels in that component to give its chosen vertex label zero, and join the chosen vertices in a path with unit-capacity edges. Each session already has both endpoints in the same component, so all demand distances are preserved and the new edges have length zero. Parallel edges can be merged by adding their capacities.

\textbf{Selecting sessions with equal source--destination distances.}
When distances differ, the distance inequality allows a code to concentrate on sessions with short distances. To bound both the common rate and the sum rate, we group the sessions of $G_H$ by source--destination distance. Let $\delta_1,\ldots,\delta_m$ be the source--destination distances of the normalized protocol. By multiplicativity, the grid labels give each session indexed by $(i_1,\ldots,i_H)$ distance $\prod_{h=1}^H\delta_{i_h}$. This product depends only on how often each index occurs, so there are at most $P_H=\binom{H+m-1}{m-1}$ groups.

Retain the group with the largest total distance and keep all vertices and edges. Write $G'_H$ for the resulting network, $k_H$ for the number of retained sessions, and $\Delta_H$ for their common distance. By~\eqref{eq:grid-totals}, $k_H\Delta_H\ge L^nD^H/P_H>0$. Fix all other inputs to zero (or to a fixed symbol for a general alphabet). By Lemma~\ref{lem:schedule}, the retained sessions still achieve unit rate simultaneously, and the scheme remains linear over $\mathbb K$ if the original protocol was linear over that field.

Let $Y$ denote fractional routing in the first case and vector linear coding over $\mathbb F$ in the second. By the distance inequality for fractional routing in the first case and Lemma~\ref{lem:rank} in the second, every achievable sum rate under $Y$, multiplied by $\Delta_H$, is at most the capacity-weighted total edge length. Using~\eqref{eq:grid-totals} and $L=2Hn$, we obtain
\begin{equation}\label{eq:group-rate}
 R_Y(G'_H)\le\frac{R_Y^\Sigma(G'_H)}{k_H}
 \le\frac{(L+2H)^n E^H}{k_H\Delta_H}
 \le\mathrm e P_H\rho^H.
\end{equation}
Since $R_X(G'_H)\ge1$ and $R_X^\Sigma(G'_H)\ge k_H$, both rate ratios are at least $(\mathrm e P_H\rho^H)^{-1}$.

Each retained index sequence occurs at every starting point in $B_0$, so $L^n\le k_H\le m^H L^n$. Thus $k_H\to\infty$ and
\begin{equation}\label{eq:session-count}
 \log k_H\le H\log m+n\log(2Hn)\le\exp(AH)
\end{equation}
for some constant $A>0$ depending only on the normalized protocol. Choose $0<\gamma<\log(1/\rho)/A$. Since $m$ is fixed, $P_H$ grows at most polynomially in $H$, so $\mathrm e P_H(\rho\exp(A\gamma))^H\to0$. Thus both ratios are at least $(\log k_H)^\gamma$ for all sufficiently large $H$, giving~\eqref{eq:amp-route} and~\eqref{eq:amp-field} in the respective cases.
\end{proof}

\subsection{Another proof of gap amplification for fractional routing}\label{sec:bgs-proof}
Braverman, Garg, and Schvartzman~\cite[Theorem~1]{bgs} allow unequal session demands. If coding achieves a larger common scaling factor for these demands than fractional routing, then some achievable rate vector lies outside the fractional routing region. We first show how to preserve this gap in the model of Section~\ref{sec:model}.

In~\cite[Definitions~16--18]{bgs}, the cost of an edge is the sum of the entropies of its two directional transcripts. Fix a scheme of duration $T$ with $s$ steps. Let $X_j$ be the symbol at step $j$ and $Y_j$ the sequence of earlier symbols sent on the same edge in the same direction. Write $Z_a$ for the full transcript on a directed edge $a$. Run $b$ independent copies. Since both endpoints know the past symbols, conditional source coding at step $j$ conveys the $b$ symbols in $bH(X_j\mid Y_j)+o(b)$ bits with vanishing error. A union bound over the $s$ possible positions of the first error gives vanishing joint error. By the chain rule, the total number of bits on each undirected edge $e$ is at most
\begin{equation}\label{eq:entropy-budget}
 b\sum_{j:\,e(j)=e} H(X_j\mid Y_j)+o(b)
 =b\bigl(H(Z_{\vec e})+H(Z_{\overleftarrow e})\bigr)+o(b)
 \le bTc_e+o(b).
\end{equation}
If the independent messages $W_i$ are nonuniform, condition each source sequence on its empirical distribution. By the law of large numbers and averaging, we can choose types converging to the respective source distributions for which the conditional error still vanishes. The resulting sources are independent and uniform, with log alphabet sizes $bH(W_i)+o(b)$.

By~\eqref{eq:entropy-budget}, one batch uses at most $bTc_e+o(b)$ bits on edge $e$. Applying the batch simulation of Section~\ref{sec:amplification-proof} with $T'=T$ gives zero-error schemes whose rates approach $H(W_i)/T$. Since the fractional routing region is closed, some finite zero-error scheme still has its rate vector outside that region.

Finally, let $N_H$ be the number of vertices of the composed network $G_H$. The reduction to a common alphabet gives a fixed $\rho=E/D<1$. Since at least one source and destination are at positive distance, a transmission path joining them has positive length, so $\rho>0$. Take $n=(|\mathcal V|-1)^H$ and $L=2Hn$. The grid contains $B_0$ and lies in $B_{H+1}$, so
\begin{equation}\label{eq:grid-size}
 L^n\le N_H\le (L+2H+2)^n,\qquad
 \log N_H\le n\log(L+2H+2)\le \exp(AH)
\end{equation}
for a constant $A>0$ depending only on the base scheme. Lemma~\ref{lem:schedule} and the distance bound for fractional routing above give $R_{\all}^0(G_H)\ge1$ and $R_{\mathrm{route}}(G_H)\le\mathrm e\,\rho^H$. Hence for any $0<\gamma<\min\{1,\log(1/\rho)/A\}$ we obtain
\begin{equation}\label{eq:routing-gain}
 \frac{R_{\all}^0(G_H)}{R_{\mathrm{route}}(G_H)}
 \ge \mathrm e^{-1}\rho^{-H}
 =\Omega\bigl((\log N_H)^\gamma\bigr).
\end{equation}
The entropy of each transcript is at most the sum of the log alphabet sizes of its symbols, so the coding lower bound also holds in the model of~\cite{bgs}.

\section{Cross-Connections and the Rate Advantage of General Network Coding}\label{sec:join}
With general network coding, we can send packets through two grids with different characteristic requirements by converting each packet once between stages. To bound Abelian group coding across both stages, we need to extend the matrix labels of either grid to the whole network. If several destinations of the first grid feed one copy of the second, their labels may differ. No constant label for that copy can then give every joining edge length zero. We connect multiple copies in a rectangular array so that constant extensions work in both directions.
\begin{theorem}\label{thm:series}
For any distinct primes $p,q$, there are constants $\alpha_{p,q},C_{p,q}>0$ and an integer $k_0(p,q)$ such that for every $k\ge k_0(p,q)$ there is a network $G$ with the following properties. Its graph is simple, connected and bipartite, with unit edge capacities and maximum degree three. Its $k$ sessions have $2k$ distinct terminal leaves.
\begin{enumerate}
\setlength{\itemsep}{2pt}
\item Under either error criterion, $R_{\all}(G)=1$ and $R_{\all}^\Sigma(G)=k$. A sequence of zero-error coding schemes approaches both values simultaneously. Each scheme uses two linear stages over $\fin p$ and $\fin q$, in that order. Between stages, a fixed injection converts each packet once from base $p$ to base $q$.
\item For every $T>0$, each Abelian group coding scheme with duration $T$, source alphabets $S_1,\ldots,S_k$ and joint error probability below $1/2$ satisfies
\begin{equation}\label{eq:series-average}
                \frac{1}{kT}\sum_i\log_2 |S_i|
                       \le C_{p,q}(\log k)^{-\alpha_{p,q}}.
\end{equation}
\end{enumerate}
\end{theorem}

\subsection{Pairing copies and converting packet representations}\label{sec:cross-pairing}
Fix distinct primes $p,q$. Protocols A and B of Section~\ref{sec:pair} run over $\fin p$ and $\fin q$, respectively. A has labels in every characteristic other than $p$, and B in characteristic $p$. For $i\in\{A,B\}$ let $\rho_i=E_i/D_i<1$ and let $\delta_i$ be the common demand distance. With both protocols fixed, apply Theorem~\ref{thm:grid} at the same depth $H$ with $L=2Hn$ in each grid's own dimension $n$. Let $a_A,a_B$ count the sessions. To give both stages unit demand distances, divide distances in grid $i$ by $\delta_i^H$ as allowed by Lemma~\ref{lem:abel}. Total edge length is then at most $\mathrm e\,a_i\rho_i^H$.

Every destination feeding a given copy of B should have the same label, and every source fed by a given copy of A should have the same label. It suffices to use the same destination index across the copies of A in the first case and the same source index across the copies of B in the second.

Use $a_B$ copies of A and $a_A$ copies of B. Each of the $K=a_Aa_B$ sessions $(i,j)$ starts
as session $i$ of $A_j$, crosses a private edge, and continues as
session $j$ of $B_i$. Give each occurrence of a transmission its
own undirected unit edge. The direction of use specifies our code.
The graph places no such restriction on other codes. Figure~\ref{fig:crossed-join} illustrates the connections and the two label extensions for $a_A=2$ and $a_B=3$.

\begin{figure}[!htb]
\centering
\begingroup
\renewcommand{\baselinestretch}{1}\selectfont
\begin{tikzpicture}[paperfig,
 cell/.style={draw=black,fill=white,line width=.72pt,rounded corners=2pt},
 selected/.style={line width=1.3pt},
 port/.style={fill=black,draw=white,line width=.55pt},
 wire/.style={draw=black,line width=.75pt,preaction={draw=white,line width=3.2pt}},
 hiwire/.style={line width=1.65pt,preaction={draw=white,line width=4pt}}]
\path (0,0) rectangle (16.2,6.76);
\draw[fguide] (8.10,.03)--(8.10,6.53);
\foreach \side/\dx in {1/0,2/8.54}{
\begin{scope}[shift={(\dx,0)}]
\ifnum\side=1
  \node[fhead] at (3.83,.23) {(a)\quad $\ell\ne p$\qquad Extend labels from $A$ to $B$};
\else
  \node[fhead] at (3.83,.23) {(b)\quad $\ell=p$\qquad Extend labels from $B$ to $A$};
\fi
\foreach \j in {1,2,3}{
 \pgfmathsetmacro{\ya}{1.57+1.71*(\j-1)}
 \foreach \i in {1,2}{
  \pgfmathsetmacro{\yb}{1.99+2.58*(\i-1)}
  \coordinate (a\i\j) at (1.85,{\ya+.33*(2*\i-3)});
  \coordinate (b\i\j) at (5.81,{\yb+.68*(\j-2)});
 }
 \ifnum\side=1
   \draw[cell] (.04,{\ya-.676}) rectangle (1.85,{\ya+.676});
   \node at (.49,\ya) {$A_{\j}$};
   \node at (1.32,{\ya-.33}) {$U_1$};
   \node at (1.32,{\ya+.33}) {$U_2$};
 \else
   \ifnum\j=2 \tikzset{boxstyle/.style={cell,selected,draw=fRed}}\else \tikzset{boxstyle/.style=cell}\fi
   \draw[boxstyle] (.04,{\ya-.676}) rectangle (1.85,{\ya+.676});
   \node at (.948,{\ya-.265}) {$A_{\j}$};
   \node at (.948,{\ya+.275}) {Fixed $V_{\j}$};
 \fi
}
\foreach \i in {1,2}{
 \pgfmathsetmacro{\yb}{1.99+2.58*(\i-1)}
 \ifnum\side=1
   \ifnum\i=2 \tikzset{boxstyle/.style={cell,selected,draw=fBlue}}\else \tikzset{boxstyle/.style=cell}\fi
   \draw[boxstyle] (5.81,{\yb-1.10}) rectangle (7.62,{\yb+1.10});
   \node at (6.715,{\yb-.28}) {$B_{\i}$};
   \node at (6.715,{\yb+.28}) {Fixed $U_{\i}$};
 \else
   \draw[cell] (5.81,{\yb-1.10}) rectangle (7.62,{\yb+1.10});
   \node at (7.16,\yb) {$B_{\i}$};
   \foreach \j in {1,2,3}{
    \node at (6.36,{\yb+.68*(\j-2)}) {$V_{\j}$};
   }
 \fi
}
\foreach \i in {1,2} \foreach \j in {1,2,3} {
  \ifnum\side=1 \def\id{\i}\else\def\id{\j}\fi
  \ifnum\id=2\else
   \draw[wire] (a\i\j) -- (b\i\j);
  \fi
}
\foreach \i in {1,2} \foreach \j in {1,2,3}{
  \ifnum\side=1 \def\id{\i}\def\cvar{fBlue}\else\def\id{\j}\def\cvar{fRed}\fi
  \ifnum\id=2
    \draw[hiwire,draw=\cvar] (a\i\j) -- (b\i\j);
  \else \def\cvar{black}\fi
  \foreach \name in {a,b}\draw[port,fill=\cvar] (\name\i\j) circle (2.7pt);
}
\ifnum\side=1
  \node at (3.83,6.205) {All three outputs feeding $B_2$ have label $U_2$.};
\else
  \node at (3.83,6.205) {Both inputs fed by $A_2$ have label $V_2$.};
\fi
\end{scope}}
\end{tikzpicture}
\endgroup
\caption{\textbf{Cross-connections and constant extensions of matrix labels.} Session $(i,j)$ connects output $i$ of $A_j$ to input $j$ of $B_i$. The thicker edges meet $B_2$ in (a) and $A_2$ in (b). Dots mark endpoints. Crossing edges remain separate. Here $\ell$ is the characteristic of the comparison field, and $U_i$ and $V_j$ are the respective output and input labels. Both extensions give every joining edge length zero.}\label{fig:crossed-join}
\end{figure}

For an independent packet in $\fin p^b$, execute the first protocol
coordinatewise. At the join, recode the packet by a fixed injection
\begin{equation}\label{eq:conversion}
       \fin p^b\ \longrightarrow\ \fin q^f,\qquad
                   f=\lceil b\log_q p\rceil .
\end{equation}
For example, write the same integer in the two bases, padding with
leading zeros. Execute the second protocol coordinatewise and invert
the injection at the destination. Both protocols work on every input,
so the image need not be uniform on $\fin q^f$. Each wire carries
at most one packet of at most $b\log_2p+\log_2q$ bits. With this
duration the common rate tends to one, with zero error.

\subsection{Bounding the average rate of codes that use both stages jointly}
An Abelian group code may use both stages and even send symbols backwards across the join. We apply Lemma~\ref{lem:abel} to the whole graph.
For a prime $\ell\ne p$, keep the labels of A and give all vertices of
$B_i$ the label of destination $i$ of A. For $\ell=p$, keep the labels
of B and give all vertices of $A_j$ the label of source $j$ of B.
Use identical labels at corresponding vertices in copies of the same grid. Each joining edge then has length zero and each end-to-end demand has distance one.

Fix an edge of A. Its length is zero for $\ell=p$, and its normalized length is the same for all $\ell\ne p$. Indeed, each transmission of the base protocol has the same length in those characteristics, and~\eqref{eq:tensor-labels} makes each grid edge length a product of such lengths. An edge of B can have positive length only for $\ell=p$. Thus after maximizing over primes on each edge in Lemma~\ref{lem:abel}, each copy of A contributes at most $\mathrm e\,a_A\rho_A^H$ and each copy of B at most $\mathrm e\,a_B\rho_B^H$, regardless of the number of primes used. The average rate of any Abelian group coding scheme with joint error probability below $1/2$ is at most
\begin{equation}\label{eq:join}
 \frac{\mathrm e\,a_Ba_A\rho_A^H+\mathrm e\,a_Aa_B\rho_B^H}{K}
             =\mathrm e(\rho_A^H+\rho_B^H).
\end{equation}
No restriction on the use of the join was imposed in deriving this inequality.

\subsection{A unit-capacity network for every sufficiently large number of sessions}
\begin{proof}[Proof of Theorem~\ref{thm:series}]
Section~\ref{sec:cross-pairing} gives a construction with $K$ sessions, and~\eqref{eq:join} bounds the average rate of Abelian group coding across the two stages. It remains to reach $k$ sessions and impose the graph conditions while preserving the bound.

For the fixed $p,q$, choose $C>0$ with $C\ge-\log\rho_i$ for $i=A,B$, large enough that $\log K\le\exp(CH)$ for both grids together. Given sufficiently large $k$, choose $H=\lfloor(\log\log k)/(2C)\rfloor$. For large $k$, $\log K\le\sqrt{\log k}$ and $K\le\sqrt k$. Take $\lfloor k/K\rfloor$ disjoint copies of the product. The remaining $k\bmod K$ sessions use separate paths with constant labels and one internal packet conversion each.

\paragraph*{Unit edges and terminal leaves}
Discard any unused supply edges. For each session, attach a distinct leaf to its original source and another to its original destination. These leaves become the new source and destination and inherit the matrix labels of their respective attachment vertices. Express the local computations in time order using
binary additions, scalar maps, one-input two-output branching gates, and
one-input packet conversions. For every value that is used several
times, supply its uses by a binary tree of copies. Each gate has its
own vertex, and all vertices replacing an original vertex have that
vertex's label in each field. Their connecting wires therefore cost
zero. Each wire carries one packet, and each gate has degree at most
three. A transmission from a vertex to itself can be computed locally.

Drop components without terminals. Each remaining component has an
edge. Subdivide one edge in each component twice, giving both new
vertices the label of the same endpoint. Use these two new vertices
as attachment points to join the components in a chain. For each
prime, translate the labels of each successive component by a common
matrix so its incoming chain edge has length zero. This preserves all
internal differences. The achieving protocol leaves the chain edges
idle. Finally subdivide every edge once with its own new vertex,
copying one endpoint label. Each subdivision preserves total length
and permits direct forwarding. Even parallel edges now give a simple
bipartite graph, with the original vertices on one side and the new
subdivision vertices on the other. The maximum degree is three.

\paragraph*{Accounting on the final graph}
Apply Lemma~\ref{lem:abel} once to the entire graph. The end-to-end distance of a session in the joined network is still one for every prime. By~\eqref{eq:join} the total contribution of the product sessions to the average rate is at most $\mathrm e(\rho_A^H+\rho_B^H)$. After the zero-error replacement in Theorem~\ref{thm:layers}, each padding session admits zero-error decoding. Its destination leaf has no local messages and receives at most $T$ bits over its only incident unit edge, so this session contributes at most $1/k$. With $\rho=\max(\rho_A,\rho_B)$ the average rate is at most
\begin{equation}\label{eq:series-exponent}
         2\mathrm e\,\rho^H+k^{-1/2}=O((\log k)^{-\alpha_{p,q}}),
         \qquad \alpha_{p,q}=-\frac{\log \rho}{2C}>0 .
\end{equation}
Here $\rho^H\le\rho^{-1}(\log k)^{-\alpha_{p,q}}$, and the implicit constant is independent of $T$ and the groups in the code. This estimate allows joint coding across all copies and padding paths.

For any coding scheme let $J_i$ index the transmissions received by destination leaf $t_i$. By~\eqref{eq:edge-budget}, at most $\prod_{j\in J_i}|U_j|\le 2^T$ incoming transcripts are possible. With no local sources, its decoder can output at most $2^T$ distinct messages. The success probability on a uniform message is at most $2^T/|S_i|$. Even with vanishing error every rate is thus at most one. All sessions can approach rate one simultaneously. Thus, under general network coding, the optimal common and sum rates are $1$ and $k$, respectively. For Abelian group codes the common rate is at most the average rate, and the sum rate is $k$ times that average. The gain for either objective is therefore at least $C_{p,q}^{-1}(\log k)^{\alpha_{p,q}}$.
\end{proof}

\ifdim\dimexpr\pagegoal-\pagetotal\relax<5\baselineskip
  \newpage
\fi
\section{Parallel Composition and Four Rate Ratios on One Network}\label{sec:parallel}
When two networks with conflicting characteristic requirements run in parallel, Abelian group coding achieves unit rate in both groups, whereas vector linear coding faces a restriction in at least one. This limits the common rate, but serving one group alone can still give a large sum rate. We therefore build a second parallel network with $t$ distinct characteristics so that any one field permits a high average rate in at most one group. The size of the construction for each group grows with $t$. We retain the two fixed characteristics for their stronger common-rate bound and use the $t$ groups to separate the sum rates.

\subsection{Connecting the groups while preserving the bounds}
For the independence of session sets separated by a cut vertex, see Liu~\emph{et al.}~\cite[Theorem~III.7]{interaction26}.

\begin{lemma}\label{lem:attach}
Consider unit-capacity networks of maximum degree at most three with pairwise distinct terminal leaves. Each session has both terminals in one connected component. They can be connected into a simple bipartite graph with the same degree bound, unit capacities and all the original sessions and terminal leaves. Given any vector linear or Abelian group code on the connected graph with error probability below $1/2$, each original network admits a zero-error code of the same class with the same duration and the same message sizes for its sessions. For vector linear coding the field is unchanged.
\end{lemma}
\begin{proof}
Discard components without terminals. Subdivide one edge in each connected component and join the new vertex by an edge to a dedicated leaf of a tree of maximum degree at most three. Finally subdivide every edge once. For a single component omit the tree. The resulting graph is simple and bipartite.

For a vector linear code change the decoders to obtain zero error. For an Abelian group code first use Theorem~\ref{thm:layers} to obtain a zero-error product of prime-field linear codes. Fix one original component and set all outside messages to zero. The component has a single attachment vertex. Whenever the exterior returns a symbol to that vertex, the vertex knows all symbols previously sent out, so it can simulate all exterior operations locally in their original order. The simulation preserves linearity over each field. Delete the exterior and contract all but one segment of each subdivided path. Contraction only adds local information, and the remaining segment respects the original capacity. Apply this procedure separately to every component.
\end{proof}

Conversely, forward along subdivided paths and leave the connecting tree idle. For a common duration $T$, repeat group $i$'s zero-error scheme of duration $T_i$ exactly $\lfloor T/T_i\rfloor$ times. With the graph fixed, let $T$ grow and then approximate the target rates arbitrarily closely in each group. The groups can run their schemes concurrently under general network coding or Abelian group coding. They can also do so under vector linear coding if all groups use the same field. We use this construction for all subsequent parallel connections.

\subsection{Two characteristics suffice for the common rate}\label{sec:two}
\begin{lemma}\label{lem:two}
There is an absolute constant $\eta>0$ such that for every sufficiently large $h$ there is an $h$-session network with the graph properties of Theorem~\ref{thm:main} and, under both error criteria,
\begin{equation}\label{eq:two-group-rates}
 R_{\ab}=1,\qquad R_{\lin}=O((\log h)^{-\eta}).
\end{equation}
\end{lemma}
\begin{proof}
Split the sessions as evenly as possible between the two protocols A and B from triples in Section~\ref{sec:matrices}, operating over $\fin2$ and $\fin3$, respectively. As in Section~\ref{sec:join}, choose a sufficiently large absolute constant $C$ and take $H=\lfloor(\log\log h)/(2C)\rfloor$ so that each grid has at most $\sqrt h$ sessions. Replicate grids within each group, fill the remainder with private paths, implement the operations by gates, and apply Lemma~\ref{lem:attach}. Running both groups concurrently gives $R_{\ab}=1$.

Odd characteristic restricts group A, and characteristic two restricts group B. Put $\rho=\max(\rho_A,\rho_B)<1$. For each vector linear coding scheme with joint error probability below $1/2$, the common rate is bounded by the average rate of the restricted group, hence by
\begin{equation}\label{eq:two-group-exponent}
 \mathrm e\rho^H+O(h^{-1/2})=O((\log h)^{-\eta}),\qquad
 \eta=-\frac{\log\rho}{2C}.
\end{equation}
The $O(h^{-1/2})$ term accounts for the fewer than $\sqrt h$ extra sessions in that group. The restricted group may vary from one scheme to the next. If all coordinatewise lower limits exceeded the bound, every coordinate would exceed it in every sufficiently late scheme, a contradiction.
\end{proof}

These two groups illustrate the effect of time sharing on the common rate. Allocating half the time to group A and half to group B throughout the network achieves common rate $1/2$. The vanishing upper bound in Lemma~\ref{lem:two} applies to $\lin$, which uses one field per coding scheme.

\subsection{Separating the sum rates with many characteristics}\label{sec:many}
\begin{lemma}\label{lem:many}
There is an absolute constant $D_0>0$ with the following property. Fix $0<\alpha<1/D_0$ and, for each sufficiently large integer $N$, put $t=\lfloor(\log\log N)^\alpha\rfloor$. There is a simple connected bipartite undirected network $G$ of maximum degree three with unit edge capacities, $N$ sessions and $2N$ distinct terminal leaves such that, under either error criterion,
\begin{equation}\label{eq:many-group-rates}
 R_{\ab}(G)=1,\qquad R_{\ab}^{\Sigma}(G)=N,\qquad
 R_{\lin}^{\Sigma}(G)=(1+o(1))N/t .
\end{equation}
\end{lemma}
\begin{proof}
Divide the $N$ sessions as evenly as possible among $t$ groups and assign a distinct prime $p$ to each group. Within each group we connect two stages in series. Both support common rate one over $\fin p$. In every other characteristic, at least one stage bounds the average rate of vector linear coding by $t^{-2}$. Thus any one finite field permits a high average rate in at most one group.

\paragraph*{From subsets to three-dimensional subspaces}
For fixed $p$, Section~\ref{sec:matrices} uses all $(p+1)$-element subsets. As $p$ grows with the number of groups, the rank estimate following~\eqref{eq:intersection-matrices} requires comparing $\binom v{p+1}$ with $v\sum_{j<p}\binom vj$. Even exceeding the single term $v\binom v{p-1}$ requires $(v-p+1)(v-p)>vp(p+1)$. The number of subsets then grows faster than any fixed power of $p$. To keep the amplified construction within the allotment of $N/t$ sessions per group, we fix the dimensions of the subspaces and vary the field size.

The number of one-dimensional subspaces in an intersection determines its dimension. In an eight-dimensional space there are only $O(q^7)$ one-dimensional subspaces, so an incidence factorization bounds the rank product by $O(q^{14})$. On the other hand, linear maps from dimension three to dimension five give $q^{15}$ distinct three-dimensional graph subspaces. This leaves room for the matrix order to exceed the rank product.
Specifically, for a prime $q\ge32$, choose any $n=32q^{14}$ such graphs $\{(v,Fv):v\in\fin q^3\}$ with $F:\fin q^3\to\fin q^5$ linear. For two of them $I,J$, let $z$ count the one-dimensional subspaces of $I\cap J$. For intersection dimensions $0,1,2,3$, the values of $z$ are $0,1,q+1,q^2+q+1$, respectively. Over fields of characteristic $\ell$ define
\begin{equation}\label{eq:subspace-matrices}
 M_{IJ}=z\quad(\ell\mid q+1),\qquad
 Z_{IJ}=\frac{z-1}{q(q+1)}\quad(\ell\nmid q(q+1)).
\end{equation}
Both matrices are symmetric with diagonal entries one. Off the diagonal, $M_{IJ}\ne0$ exactly when $z=1$, where $Z_{IJ}=0$. Thus the two matrices satisfy~\eqref{eq:support} in either order. The matrix of intersection counts is the product of the incidence matrix of the chosen subspaces against all one-dimensional subspaces and its transpose. Subtracting the all-ones matrix increases rank by at most one. Hence we can take
\begin{equation}\label{eq:subspace-ranks}
 h=r=1+(q^8-1)/(q-1)<2q^7,\qquad n>4hr .
\end{equation}

In Theorem~\ref{thm:pair}, using $M$ for communication and $Z$ for the rank bound gives a protocol $P^+(q)$. Interchanging their roles gives $P^-(q)$. The first runs in any characteristic dividing $q+1$ and bounds rates in every characteristic $\ell\nmid q(q+1)$. The second runs in any characteristic not dividing $q(q+1)$ and bounds rates in every characteristic $\ell\mid q+1$.

\paragraph*{Two stages suffice to restrict all other characteristics}
By the prime number theorem, for all sufficiently large $t$ we can choose $t$ distinct primes in $(t,t^2]$. Fix one of them, $p$. Linnik's theorem~\cite{linnik1,linnik2} gives a prime $Q\equiv-1\pmod p$ with $Q\le p^{O(1)}$. The first stage $P^+(Q)$ can thus run in characteristic $p$. It bounds rates in every characteristic not dividing $Q(Q+1)$. The remaining characteristics are precisely the prime factors of $Q(Q+1)$ other than $p$. Put
\begin{equation}\label{eq:modulus}
 B=\frac{Q(Q+1)}{p^{v_p(Q+1)}} ,
\end{equation}
where $v_p(Q+1)$ is the multiplicity of $p$ in $Q+1$. The second stage $P^-(R)$ bounds all remaining characteristics if $B$ divides $R+1$. To run this stage in characteristic $p$, we also need $p\nmid R(R+1)$. Since $p$ is odd, $R\equiv1\pmod p$ suffices. As $\gcd(B,p)=1$, the Chinese remainder theorem combines the congruences
\begin{equation}\label{eq:congruences}
 R\equiv-1\pmod B,\qquad R\equiv1\pmod p
\end{equation}
into a reduced residue class modulo $Bp$. A second application of Linnik's theorem gives a prime $R\le(Bp)^{O(1)}=p^{O(1)}$ in this class. Both parameters are large enough for the construction above since $Q\ge p-1$ and $R\ge p+1$.

Use $P^+(Q)$ and $P^-(R)$ as the two base protocols. Since $p$ is odd, $R(R+1)\equiv2\pmod p$ implies $p\nmid R(R+1)$. Together with $p\mid Q+1$, this lets both stages run over $\fin p$. For any prime $\ell\ne p$, the first stage restricts characteristic $\ell$ if $\ell\nmid Q(Q+1)$. Otherwise $\ell\mid B$, so $\ell\mid R+1$ and the second stage restricts characteristic $\ell$.

\paragraph*{Amplification and series composition}
In each stage take $s=8n$. Since the number $c$ of off-diagonal nonzeros is at most $n^2$, \eqref{eq:saving} gives
\begin{equation}\label{eq:relative-saving}
 1-\rho=\frac{s(n-2hr)-2c}{2ns(2rs-1)}
 \ge\frac{1}{16rs},\qquad \rho=E/D .
\end{equation}
Choose $H=\lceil\log(\mathrm e t^2)/(1-\rho)\rceil$ layers separately for each stage. All source--destination distances are equal and positive. By Theorem~\ref{thm:grid}, any vector linear coding scheme over a comparison field with joint error probability below $1/2$ has average rate at most $\mathrm e\rho^H\le t^{-2}$.

Connect the two grids in series by the rectangular pairing of Section~\ref{sec:join}. Both stages run over $\fin p$, so forwarding at the junctions achieves common rate one. For any characteristic $\ell\ne p$, choose a stage that restricts it and extend its labeling by a constant on each copy of the other stage. All joining edges have length zero. The total edge length and the sum of the source--destination distances of the chosen stage are both multiplied by the number of sessions in the other stage, and the end-to-end distances remain equal. Hence the bound $t^{-2}$ on the average rate holds even for joint coding across both stages.

\paragraph*{Number of sessions and sum rate}
Both parameters $q\in\{Q,R\}$ satisfy $q\le t^{O(1)}$. The base protocol has $m=2(ns)^2$ sessions. Each addition uses $2ns$ paths of $O(s)$ steps and at most $h+c$ extra transmissions. Thus $m$, the displacement dimension $d$, and the depth $H=O(rs\log t)$ are all polynomially bounded in $t$. The number of sessions in one grid from Section~\ref{sec:grid} satisfies
\begin{equation}\label{eq:group-size}
 A=m^H(2Hd^H)^{d^H},\qquad
 \log\log A=O(H\log(2dm)).
\end{equation}
The number $K$ of sessions in the series network is the product of the two grid sizes. Thus $\log\log K\le t^{D_0}$ for an absolute constant $D_0>0$ independent of the group. Since $\alpha D_0<1$, we have $t^{D_0}=o(\log\log N)$ and hence $K\le\sqrt{N/t}$ in every group.

Replicate the series network in each group and fill the remainder with individual paths to reach $\lfloor N/t\rfloor$ or $\lceil N/t\rceil$ sessions. Implement each group's operations over its assigned prime field by gates as in Section~\ref{sec:join}. Each gate inherits all comparison-field labels of its original vertex, so the new internal edges have length zero. Apply Lemma~\ref{lem:attach} to connect the components. Repeating the schemes independently over a common duration lets zero-error Abelian group coding approach the leaf cut bound of one simultaneously for every session.

A vector linear coding scheme uses a single field, whose characteristic matches at most one group. With joint error probability below $1/2$, it admits exact decoding, so every session has rate at most one. By Lemma~\ref{lem:attach}, each complete copy of the series network in every other group has average rate at most $t^{-2}$. Including the extra paths, the sum rate is at most
\begin{equation}\label{eq:group-sum}
 \lceil N/t\rceil+Nt^{-2}+t\sqrt{N/t}=(1+o(1))N/t.
\end{equation}
The bound is uniform in the field. At fixed $N$, the sum of the coordinatewise lower limits is at most the lower limit of the sum, so the bound holds for achievable rates. Use the field of a largest group and zero-dimensional sources elsewhere for the matching lower bound.
\end{proof}

If whole-network time sharing among fields is allowed, serving each group for a fraction $1/t$ of the time achieves common rate $1/t$. The sum-rate bound still holds by averaging, so the optimal common rate is $(1+o(1))/t$.

\subsection{Four rate ratios on the same network}\label{sec:balance}
\begin{proof}[Proof of the lower bounds in Theorem~\ref{thm:main}]
For the $t$ groups in Lemma~\ref{lem:many}, the optimal vector linear sum rate is $(1+o(1))N/t$. For the common rate, a full copy in a group whose characteristic does not match the chosen field gives the bound $t^{-2}$. With $t=\lfloor(\log\log N)^\alpha\rfloor$, this bound decays as a power of $1/\log\log N$. Setting aside just $h=\lfloor\sqrt k\rfloor$ sessions for the two fixed characteristics of Lemma~\ref{lem:two} gives the stronger common-rate bound $O((\log k)^{-\eta})$. We reserve most sessions for the series construction of Theorem~\ref{thm:series}.

Let $a=\alpha_{2,3}$ come from Theorem~\ref{thm:series} and let $\eta$ and $D_0$ come from Lemmas~\ref{lem:two} and~\ref{lem:many}, respectively. Write $L=\log k$. We use several copies of the series construction, each with $u$ sessions. Increasing $u$ tightens the upper bound on Abelian group coding but weakens the lower bound from routing. With $\log u\sim L^\gamma$, we will obtain exponents of at least $\eta-\gamma$ and $a\gamma$ for the two common-rate gains. To keep both above $\alpha$ and meet the hypothesis of Lemma~\ref{lem:many}, choose
\begin{equation}\label{eq:exponent-choice}
 0<\gamma<\min\{1,\eta\},\qquad
 0<\alpha<\min\{1/D_0,a\gamma,\eta-\gamma\}.
\end{equation}
Set
\begin{equation}\label{eq:part-sizes}
 h=\lfloor\sqrt k\rfloor,\quad N=\lfloor k/L^\alpha\rfloor,\quad
 u=\lfloor\exp(L^\gamma)\rfloor,\quad t=\lfloor(\log\log N)^\alpha\rfloor.
\end{equation}
Since $h+N=o(k)$ and $u=k^{o(1)}$, the allocation in Table~\ref{tab:allocation} is feasible for all sufficiently large $k$.

\begin{table}[!htb]
\centering\small
\caption{Allocation of sessions among the three parts of the network.}\label{tab:allocation}
\begin{tabular}{@{}lll@{}}
\toprule
Construction & Sessions & Result used\\
\midrule
Two characteristics in parallel & $h$ & Lemma~\ref{lem:two}\\
$t$ groups in parallel & $N$ & Lemma~\ref{lem:many}\\
Copies of the series network and extra paths & $k-h-N$ & Theorem~\ref{thm:series}\\
\bottomrule
\end{tabular}
\end{table}

The third part uses $\lfloor(k-h-N)/u\rfloor$ copies of the series network with $u$ sessions each, and a private path for each of the fewer than $u$ remaining sessions. Connect the three parts by Lemma~\ref{lem:attach}. Under general network coding, zero-error schemes approach the leaf bound of one simultaneously for every session, giving $R_{\all}=1$ and $R_{\all}^\Sigma=k$.

\paragraph*{Common rate}
The first part gives $R_{\lin}=O(L^{-\eta})$. Any complete copy in the third gives $R_{\ab}=O((\log u)^{-a})=O(L^{-a\gamma})$. Comparing Abelian group coding to vector linear coding also requires a lower bound on $R_{\ab}$. Apply the fractional routing bound in Section~\ref{sec:upper} to each copy separately. Each copy has $u$ sessions and an optimal common rate of one under general network coding, so fractional routing achieves $\Omega(1/\log u)$. All remaining sessions can approach unit rate under Abelian group coding. Running these codes concurrently gives $R_{\ab}=\Omega(L^{-\gamma})$. Thus
\begin{equation}\label{eq:common-gains}
 \frac{R_{\ab}}{R_{\lin}}=\Omega(L^{\eta-\gamma}),\qquad
 \frac{R_{\all}}{R_{\ab}}=\Omega(L^{a\gamma}).
\end{equation}
This is why we split the third part into smaller copies. Each incurs only the routing loss corresponding to $\log u$. The choice of $\alpha$ gives~\eqref{eq:chain-min}.

\paragraph*{Sum rate}
By Lemma~\ref{lem:attach} and Theorem~\ref{thm:series}, the first and third parts together contribute at most
\begin{equation}\label{eq:remaining-sum}
 h+u+O(kL^{-a\gamma})=o(N/t)
\end{equation}
to the Abelian group sum rate. Indeed, $h+u=k^{1/2+o(1)}$, $N/t=k^{1-o(1)}$, and $tL^{\alpha-a\gamma}=o(1)$ since $t\sim(\log L)^\alpha$ and $\alpha<a\gamma$. The same bound applies to vector linear coding.

The second part alone achieves sum rate $N$ under Abelian group coding. Lemma~\ref{lem:many} and the terminal leaf capacities give
\begin{equation}\label{eq:parallel-sum}
 R_{\lin}^\Sigma=O(N/t),\qquad N\le R_{\ab}^\Sigma\le N+o(N/t).
\end{equation}
Since $R_{\all}^\Sigma=k$, it follows that
\begin{equation}\label{eq:sum-gains}
 \frac{R_{\ab}^\Sigma}{R_{\lin}^\Sigma}=\Omega(t)=\Omega((\log\log k)^\alpha),\qquad
 \frac{R_{\all}^\Sigma}{R_{\ab}^\Sigma}=\Omega(k/N)=\Omega((\log k)^\alpha).
\end{equation}
Taking the smallest of the four lower-bound constants gives~\eqref{eq:chain-min} and~\eqref{eq:chain-sum}. By Section~\ref{sec:allocation}, network-wide time sharing preserves the supremum of the sum rate. The same graph works under both error criteria.
\end{proof}

\section{The Multicommodity Flow-Cut Gap and Upper Bounds on Network Coding Rates}\label{sec:upper}
\newtheorem{corollary}{Corollary}
To bound the flow-cut gap we need a family of cuts that separates every positive demand while controlling the total weight of cuts crossing each edge. A minimum vertex cover of the demand graph contains at least one endpoint of every positive demand, so sampling from the cover suffices. We decrease the sampling probability across levels so that the lower bounds on separation probabilities telescope. Each level contributes at most the length of an edge to the weight cutting it. The resulting bound depends logarithmically on the size of the cover, with leading coefficient one for logarithms to base two.

\subsection{The flow-cut gap for undirected multicommodity flow}
\begin{proof}[Proof of Theorem~\ref{thm:flow-cut}]
Assign nonnegative lengths $l_e$ to the edges and let $d$ be the resulting shortest-path distance. By linear programming duality for multicommodity flow, it suffices to prove
\begin{equation}\label{eq:flow-cut-dual}
 \Phi\sum_i D_i d(s_i,t_i)\leq(\log_2\tau+C)\sum_e c_e l_e.
\end{equation}
To this end, we take a weighted sum of the inequalities
\begin{equation}\label{eq:cut-ratio}
 \Phi D(U)\leq c(\partial U)
\end{equation}
over a family of random cuts. We choose the cuts and weights so that the total weight separating the endpoints of each positive demand is at least their distance, while the total weight cutting each edge is at most $\log_2\tau+C$ times its length.

\noindent\textbf{1) Constructing the random cuts.}\enspace Fix a minimum vertex cover $K$ of the demand graph, so $|K|=\tau$. At level $j$, sample the vertices of $K$ independently, omitting each with probability $q_j$. If two disjoint balls contain $a$ and $b$ vertices of $K$, their respective probabilities of containing no selected vertex are $q_j^a$ and $q_j^b$. The geometric mean is $q_j^{(a+b)/2}$. To make this equal to the probability $q_{j+1}^{a+b}$ of missing both balls at the next level, take $q_{j+1}=\sqrt{q_j}$. Specifically, let
\begin{equation}\label{eq:sampling-probabilities}
 q_j=4^{-2^{-j}},\qquad j=0,1,\ldots.
\end{equation}
Let $S_j$ consist of the vertices selected at level $j$, each with probability $1-q_j$. For each radius $x\geq0$, let
\begin{equation}\label{eq:random-cut}
 U_j(x)=\{v\in V:d(v,S_j)\leq x\}.
\end{equation}
If $S_j$ is empty, set $U_j(x)=\varnothing$.

Integrate the cut inequality over the radius $x$, take expectations, and sum over $j\geq0$. Count level $0$ twice to cover the boundary term in the telescoping sum below. All terms are nonnegative, so we may interchange these operations.

\noindent\textbf{2) Total weight cutting an edge.}\enspace When $S_j$ is nonempty, the radii for which the cut separates the endpoints of $e=\{u,v\}$ form an interval of length
\begin{equation}\label{eq:cut-interval}
 |d(u,S_j)-d(v,S_j)|\leq l_e.
\end{equation}
Since $S_j$ is empty with probability $q_j^\tau$, the total weight cutting $e$ is at most $\Gamma_\tau l_e$, where
\begin{equation}\label{eq:edge-weight}
 \Gamma_\tau=(1-q_0^\tau)+\sum_{j\geq0}(1-q_j^\tau).
\end{equation}
Let $J=\lceil\log_2\tau\rceil$. Each of the first $J$ terms in the sum contributes at most $1$. For the remaining terms, we use
\begin{equation}\label{eq:tail-bound}
 1-q_j^\tau\leq\tau(\log 4)2^{-j}
\end{equation}
to obtain
\begin{equation}\label{eq:total-weight}
\begin{aligned}
 \Gamma_\tau
 &\leq 1+J+2\tau(\log 4)2^{-J}\\
 &\leq 1+\lceil\log_2\tau\rceil+2\log 4\\
 &\leq \log_2\tau+O(1).
\end{aligned}
\end{equation}

\noindent\textbf{3) Total weight separating a source--destination pair.}\enspace Fix a positive demand $D_i$ and a radius
\begin{equation}\label{eq:radius-range}
 0\leq x<d(s_i,t_i)/2.
\end{equation}
The closed balls of radius $x$ centered at $s_i$ and $t_i$ are disjoint. Let $a$ and $b$ be the numbers of vertices of $K$ in the two balls, respectively, and put $m=a+b$. Since $K$ covers the demand graph, at least one of $s_i,t_i$ belongs to $K$, so $m\geq1$.

The cut separates the pair exactly when one of the two balls contains a selected vertex and the other does not. By the arithmetic--geometric mean inequality, the probability of this event at level $j$ satisfies
\begin{equation}\label{eq:separation-probability}
\begin{aligned}
 P_j&=q_j^a+q_j^b-2q_j^m\\
 &\geq2(q_j^{m/2}-q_j^m)\\
 &=2(q_{j+1}^m-q_j^m).
\end{aligned}
\end{equation}
Summing over the levels makes the right-hand side telescope. Since $q_j\to1$, we have
\begin{equation}\label{eq:telescope}
 \sum_{j\geq0}P_j\geq2(1-q_0^m).
\end{equation}
Counting level $0$ once more covers the remaining term. Indeed, $q_1=1/2$, $q_0=1/4$, and $m\geq1$ give
\begin{equation}\label{eq:boundary-term}
 P_0\geq2(q_1^m-q_0^m)\geq2q_0^m.
\end{equation}
Hence
\begin{equation}\label{eq:probability-sum}
 P_0+\sum_{j\geq0}P_j\geq2.
\end{equation}
Integrating over the stated range of radii shows that the total weight separating the pair is at least
\begin{equation}\label{eq:separated-weight}
 2\cdot\frac{d(s_i,t_i)}2=d(s_i,t_i).
\end{equation}
Combining this with the upper bound on the total weight cutting each edge gives
\begin{equation}\label{eq:weighted-cuts}
 \Phi\sum_i D_i d(s_i,t_i)\leq\Gamma_\tau\sum_e c_e l_e.
\end{equation}
By linear programming duality for maximum concurrent flow,
\begin{equation}\label{eq:flow-lp}
 \lambda^*=\min_{\substack{l_e\geq0\\\sum_i D_i d(s_i,t_i)\geq1}}
 \sum_e c_e l_e\geq\frac{\Phi}{\Gamma_\tau}.
\end{equation}
Thus
\begin{equation}\label{eq:flow-cut-conclusion}
 \frac{\Phi}{\lambda^*}\leq\Gamma_\tau\leq\log_2\tau+O(1).\qedhere
\end{equation}
\end{proof}

\subsection{Upper bounds on network coding rates}
In an undirected multiple-unicast network, form the demand graph by adding an edge for each source--destination pair. The set of all sources is a vertex cover, so $\tau\leq k$. Combining Theorem~\ref{thm:flow-cut} with the cut-set bound gives the following corollary.

\begin{corollary}[Network coding versus fractional routing]\label{cor:coding-routing}
Let $G$ be an undirected multiple-unicast network with $k$ sessions, and let $\tau$ be the vertex cover number of its demand graph. For every rate vector $\mathbf r$ achievable by general network coding, fractional routing achieves
\begin{equation}\label{eq:routed-vector}
 \frac{\mathbf r}{\log_2\tau+C},
\end{equation}
where $C$ is the absolute constant in Theorem~\ref{thm:flow-cut}. In particular,
\begin{equation}\label{eq:routing-ratios}
 \frac{R_{\all}(G)}{R_{\mathrm{route}}(G)}\leq\log_2\tau+C,\qquad
 \frac{R_{\all}^\Sigma(G)}{R_{\mathrm{route}}^\Sigma(G)}\leq\log_2\tau+C.
\end{equation}
These bounds hold under both the zero-error and vanishing-error criteria.
\end{corollary}

\begin{proof}
Fix a rate vector $\mathbf r$ achievable by general network coding. For any cut, the local source messages on one side and all incoming symbols determine that side's observations in chronological order. Let $B$ be the joint entropy in bits of the messages that this side must recover from the other side. By independence, conditioning on the local source messages leaves this entropy unchanged. For joint error probability $P_e$, Fano's inequality~\cite[Theorem~2.10.1]{ct} bounds $(1-P_e)B-1$ by the incoming bit budget. Adding the inequalities for the two directions, dividing by $T$, and taking limits gives, for every $U\subseteq V$, the cut-set bound
\begin{equation}\label{eq:cutset}
 \sum_{i:\,|U\cap\{s_i,t_i\}|=1} r_i\leq\sum_{e\in\partial U}c_e.
\end{equation}

Suppose $\mathbf r\ne0$ and set $D_i=r_i$ for each commodity $i$. The cut-set bound implies $\Phi\geq1$. Removing zero demands leaves a demand graph with vertex cover number at most $\tau$. By Theorem~\ref{thm:flow-cut}, the maximum concurrent flow value satisfies
\begin{equation}\label{eq:concurrent-flow}
 \lambda^*\geq\frac{1}{\log_2\tau+C}.
\end{equation}
Thus fractional routing achieves $\mathbf r/(\log_2\tau+C)$. Both the common rate and the sum rate scale by the same factor, proving the corollary.
\end{proof}

For rational path flows, choose $T$ to be a common multiple of their denominators. Forwarding $Tx_{iP}$ bits of message $i$ along each path $P$ in path order gives a zero-error binary linear code. Arbitrary path flows can be approximated from below by rational ones. Thus the optimal common and sum rates under vector linear coding are at least the corresponding rates under fractional routing. Combining this fact with Corollary~\ref{cor:coding-routing} and $\tau\leq k$ gives~\eqref{eq:universal-bounds}. This completes the proof of Theorem~\ref{thm:main}.

\subsection{Embedding finite metric spaces into \texorpdfstring{$L_1$}{L1}}\label{sec:metric-embedding}
The proof of Theorem~\ref{thm:flow-cut} only needs the sampling set $K$ to contain at least one endpoint of each positive demand. Taking $K$ to be the entire point set gives a single family of cuts that controls all pairwise distances simultaneously.

\begin{corollary}[Embedding finite metric spaces]\label{cor:metric-embedding}
Every $n$-point metric space embeds into $L_1$ with distortion at most $\log_2 n+O(1)$.
\end{corollary}

\begin{proof}
Let $(X,d)$ be an $n$-point metric space. Apply the random cut construction in the proof of Theorem~\ref{thm:flow-cut} with $K=X$. For each nonempty proper subset $U\subsetneq X$, let $w_U$ be the total weight of the cuts for which $U_j(x)=U$. For any $u\in U$ and $v\notin U$, step~2 of the proof of Theorem~\ref{thm:flow-cut} gives $w_U\leq\Gamma_n d(u,v)<\infty$. Define a vector in $\ell_1$ with one coordinate for each nonempty proper subset by
\begin{equation}\label{eq:embedding}
 f(u)=\bigl(w_U\mathbf 1_U(u)\bigr)_{\varnothing\ne U\subsetneq X}.
\end{equation}
Then $\|f(u)-f(v)\|_1$ is exactly the total weight of the cuts separating $u$ and $v$. By steps~2 and~3 of that proof, for all $u,v\in X$ we have
\begin{equation}\label{eq:embedding-distortion}
 d(u,v)\leq\|f(u)-f(v)\|_1\leq\Gamma_n d(u,v).
\end{equation}
The claim follows from $\Gamma_n\leq\log_2 n+O(1)$.
\end{proof}

\section{Conclusion}\label{sec:discussion}
For every sufficiently large $k$, we construct a single undirected multiple-unicast network with $k$ sessions on which Abelian group coding outperforms vector linear coding and general network coding outperforms Abelian group coding. In both comparisons, the ratios of the optimal common rates and of the optimal sum rates tend to infinity as $k$ grows. By Theorem~\ref{thm:layers}, splitting the capacity of each edge among parallel vector linear codes over prime fields gives exactly the rate region of Abelian group coding. In this representation, different parts of the network can use different characteristics, but the codes over distinct prime fields operate independently. In our construction, general network coding gains a further advantage by converting message representations across characteristics.

The tools we developed for analysis and construction apply beyond these particular networks. The layerwise linearization in Theorem~\ref{thm:layers} and the matrix rank-distance bound in Theorem~\ref{thm:ag-rank} apply to every undirected multiple-unicast network. Together they give rate bounds that depend on field characteristic and allow bidirectional communication without requiring intermediate nodes to decode. In the proof of Theorem~\ref{thm:amplify}, the full grid is independent of the choice of distance. When the source--destination distances differ, we group the sessions by distance and retain the group with the largest total distance. The construction applies whenever the distance inequality for the comparison class holds on the grid and both source--destination distances and transmission lengths multiply across layers. If general network coding or vector linear coding over a fixed finite field achieves a common rate above this bound on a finite undirected network, the construction yields unbounded gains over the comparison class in both common rate and sum rate on the same sequence of networks. We use matrix rank distances for vector linear coding over a given field and shortest-path distances for fractional routing.

Section~\ref{sec:upper} constructs random cuts by sampling from a minimum vertex cover of the demand graph and uses a telescoping sum to bound the total weight of cuts separating each source--destination pair. This argument is independent of the coding model. For undirected multicommodity flow, Theorem~\ref{thm:flow-cut} sharpens the upper bound on the flow-cut gap to $\log_2\tau+O(1)$, where $\tau$ is the vertex cover number of the demand graph. Together with the cut-set bound, this gives the universal upper bound of $\log_2 k+O(1)$ on the four rate ratios in Theorem~\ref{thm:main}. It also shows that if $\tau$ stays bounded, all rate ratios among the three coding classes remain bounded even as the number of sessions grows arbitrarily large. When we sample from the entire point set, the same random cut construction embeds any $n$-point metric space into $L_1$ with distortion at most $\log_2 n+O(1)$.

\section*{Acknowledgment}
\phantomsection\addcontentsline{toc}{section}{Acknowledgment}
The authors posed the problem, articulated the motivation for the study, guided the search for proofs, and led the revisions. OpenAI's ChatGPT (Codex) contributed to the constructions and proofs in Sections~\ref{sec:price}--\ref{sec:upper}, helped draft and revise the manuscript, and produced the figures, tables, and verification code. The authors take full responsibility for the paper.

\end{document}